\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsfonts,amssymb,amsthm,booktabs}
\usepackage[letterpaper,textwidth=6in,textheight=9.12in,centering]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,citecolor=blue,linkcolor=blue,bookmarks=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}

\newcommand{\OO}{\mathcal O}
\newcommand{\HTP}{\operatorname{HTP}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\Supp}{\operatorname{Supp}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\htw}{\mathrm h}

\newcommand{\vp}{v_{\mathfrak p}}
\newcommand{\Vol}{\operatorname{vol}}
\newcommand{\pp}{\mathfrak p}

\def\Z{\mathbb Z}
\def\N{\mathbb N}

\def\Q{\mathbb Q}

\def\R{\mathbb R}

\def\F{\mathbb F}

\def\bg{\bigg}
\def\({\bg(}
\def\){\bg)}
\def\t{\text}
\def\f{\frac}
\def\mo{{\rm{mod}\ }}
\def\pmod#1{\ (\mo\ #1)}

\def\lcm{\rm{lcm}}
\def\ord{{\rm ord}}

\def\eq{\equiv}

\allowdisplaybreaks[2]

\newcommand{\DD}{\mathcal D}
\begin{document}
\title[17 unknowns for Hilbert's tenth problem over $\mathbb Q$]
{17 unknowns for Hilbert's tenth problem over $\mathbb Q$}
\author[Zhi-Wei Sun]{Zhi-Wei Sun}

\address{School of Mathematics, Nanjing
University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}

\keywords{Undecidability, Hilbert's tenth problem, rational numbers, elliptic curves.
\newline \indent
Supported by the National Natural Science Foundation of China (grant no. 12371004).}

\begin{abstract} In 2026 OpenAI showed that Hilbert's tenth problem over the field $\mathbb Q$
of rational numbers is undecidable. In this paper, we prove further that there is no algorithm to decide for any polynomial
equation $P(x_1,\ldots,x_{17})=0$ with integer coefficients whether it has solutions with $x_1,\ldots,x_{17}\in\mathbb Q$.
\end{abstract}

\maketitle
\section{Introduction}

Let $R$ be a ring containing $\Z$ as a subring. Hilbert's Tenth Problem over $R$
asks for an algorithm to decide for any polynomial equation $P(x_1,\ldots,x_n)=0$ with integer coefficients whether it has solutions with $x_1,\ldots,x_n\in R$.
By the  work of Davis, Putnam and Robinson \cite{DPR} and Matiyasevich \cite{Mat}, HTP over $\Z$
is undecidable. In 2026, OpenAI \cite{OAI} proved that HTP over $\Q$ is also undecidable.
For a positive integer $n$, write $\HTP_n(R)$ for the decision problem whether a given polynomial in $\Z[X_1,\ldots,X_n]$ has a zero in $R^n$. Recently, Sun and Xie \cite{SunXie} showed that $\HTP_{5}(\Z)$
is undecidable, which improves Sun's previous records (see, e.g., \cite{S21}). The OpenAI paper \cite{OAI} on HTP over $\Q$ concludes with the following sentence: {\it The construction supplies no bound on the number
of variables or coefficient heights}. In the preprint \cite{old}, Sun proved that $\HTP_{27}(\Q)$
is undecidable. 

 In view of OpenAI's recent solution \cite{Voj} to the Vojta conjecture,
 here we make further progress on HTP over $\Q$ and mainly establish the following new result.
 
\begin{theorem}\label{main}  $\HTP_{17}(\Q)$ is undecidable. 
\end{theorem}

Our proof uses the results of \cite{SunXie,Voj,AW,BB} as specified below, in particular the truncated height inequality in the preprint \cite{Voj}.

In the construction of \cite{old}, eleven elliptic points cost twenty-two rational parameters. We use three index points, one anchor and one comparison point. Write $n_i$ for the three integer indices and $u_i$ for their proposed rational values. For an indeterminate $X$, define
\[
 n(X)=n_1+X n_2+X^2n_3\ \ \t{and}\ \  u(X)=u_1+X u_2+X^2u_3 .
\]
At each mark $a$ we compare $u(a)$ and $n(a)$. If $u_i\ne n_i$ for some $i=1,2,3$, the nonzero polynomial $u(X)-n(X)$ has degree at most two and hence vanishes at no more than two of the twelve marks. The other marks supply enough distinct primes to contradict the height of the nonzero differences. In the opposite direction the comparison point can approximate different multiples at different primes. The Chinese remainder theorem requires control of the common divisors of reduction orders as well as avoidance of divisibility by the other contact primes.

The ten point coordinates are supplemented by $u_1,u_2,u_3$, a slope $\eta$, two parameters $s,t$ for simultaneous square tests and a single root coordinate. This last coordinate includes the fourth variable of the mixed integer representation. We impose a cutoff on the slope, so a single integer solution suffices.

The starting point is the undecidability result of Sun and Xie \cite[Theorem 1.1, in particular (1.1)]{SunXie}. We use Theorem A of \cite{Voj} only at degree one, both for $abc$ and for a simultaneous count of primes of contact. The one-variable parity count in \cite[Lemma 5.1]{fields} motivates the two-variable argument below. The prime input is based on the method of Achenjang and Woo \cite{AW}; in Appendix~\ref{appa} we justify the fixed archimedean restriction with a shortened Type I range. We strengthen the test of Bhargava and Burungale \cite[Lemma 2.2]{BB} by prescribing an additional square class, using the genus-point criterion \cite{TYZ}. We give the further estimates on reduction orders below.

Throughout this paper, $\N=\{0,1,\ldots\}$, $\|\cdot\|_\infty$ is the maximum norm, and $\htw$ is the absolute logarithmic Weil height. For $a,b\in\Z$ with $b>0$ and $\gcd(a,b)=1$ we have $\htw(a/b)=\log\max(|a|,|b|)$. Explicitly, over a number field $L$ we use $[L:\Q]^{-1}\sum_v [L_v:\Q_v]\log\max(1,|x|_v)$, with the usual absolute values extending those on $\Q$. At a prime $\pp$ of a number field over a rational prime $p$, use the additive valuation $\vp$ normalized by $\vp(p)=1$, with $\vp(0)=+\infty$. Write $\mathfrak m_{\pp}$ for the maximal ideal of the valuation ring of the completion at $\pp$. On $\Q$ use the corresponding valuation $v_p$. The symbol $O$ on a curve denotes its identity and $[n]$ denotes multiplication by $n$. Write $\mathbf n=(n_1,n_2,n_3)$ and $\mathbf u=(u_1,u_2,u_3)$. All bounded errors in height estimates may depend on the input and fixed data, but not on the cutoff or witness.

By \cite[Theorem 1.1, in particular (1.1)]{SunXie}, there is no algorithm deciding whether a given polynomial $P_0(x_1,x_2,x_3,t)$ with integer coefficients has a zero in $\Z^3\times\N$. We use this decision problem directly. The constant-polynomial cases are decidable immediately, so suppose that $P_0$ has degree $d>0$. The following change of variables ensures that the last coordinate, which will initially be encoded by a rational root, is integral once the first three coordinates have been proved integral.

Let $P_d$ be the highest homogeneous part of $P_0$. For some $s_0\in\{0,\ldots,d\}$, the polynomial $P_d(\mathbf x,-s_0x_1)$ is nonzero; otherwise $P_d$ would be divisible by $d+1$ distinct linear polynomials. Choose $\mathbf v\in\Z^3$ with $c=P_d(\mathbf v,-s_0v_1)\ne0$ and an integer $B>1+\log_2|c|$. Set
\begin{equation}\label{shear}
 \mathbf x=\mathbf u+\mathbf v w^B,\qquad
 \tau=w-s_0x_1,\qquad q(\mathbf u,w)=P_0(\mathbf x,\tau).
\end{equation}
Here $\tau$ denotes the original last coordinate, not an additional unknown. The substitution is an integral bijection with inverse $w=t+s_0x_1$ and $\mathbf u=\mathbf x-\mathbf v w^B$. Hence
\begin{equation}\label{sourceeq}
 \begin{split}
 &\exists\,(\mathbf x,t)\in\Z^3\times\N\,[P_0(\mathbf x,t)=0]
 \\
 \Longleftrightarrow& \exists\, (\mathbf u,w)\in\Z^3\times\Z\,[q(\mathbf u,w)=0\land  \tau(\mathbf u,w)\ge0].
 \end{split}
\end{equation}
As a polynomial in $w$, $q$ has leading term $cw^{Bd}$, and every other term has degree at most $Bd-B+1$: at least one factor of degree $B$ is either omitted or replaced by a factor of degree at most one. If $\mathbf u\in\Z^3$ and $v_p(w)<0$ for some prime $p$, then $v_p(c)<B-1$ shows that the leading term has strictly smaller valuation than every other term. Thus $q(\mathbf u,w)=0$ with $\mathbf u\in\Z^3$ and $w\in\Q$ implies $w\in\Z$. All choices in this change of variables are effective.

For later convenience, we set $M=8\prod_{\substack{3\le p\le1000\\p\ \mathrm{prime}}}p$. For a rational slope $\eta$, we put
\begin{equation}\label{sign}
 U_0=1+M\tau,\quad V_0'=4U_0-1,\quad
 \Lambda=U_0\eta^2+V_0',\quad R=\frac{\Lambda}{1+\Lambda^2}.
\end{equation}
When $\tau$ is integral, $\Lambda>0$ is equivalent to $\tau\ge0$.

\section{Elliptic points and two height estimates}\label{sec:ell}
\subsection{A cyclic group}
As in \cite{OAI}, take
\[
 F=\Q(\sqrt2),\qquad d_0=75-53\sqrt2,\qquad E:y^2=x^3-d_0^2 x .
\]
Conjugation over $\Q$ is denoted by $\sigma$, acting also on curves, points and expressions. The first embedding sends $\sqrt2$ to the positive root. We have $d_0 d_0^\sigma=7$. For points in the cyclic group below use the two functions
\[
 Z=-x/y\ \ \t{and}\ \ \rho=1/x\ \ \t{with}\ \ Z(O)=\rho(O)=0.
\]
On the conjugate curve use the same formulas. Away from $O$ the relevant denominators do not vanish, since their zeros on the curve are two-torsion and the cyclic group is torsion-free. At the origin $O$ the function $Z$ is a local parameter and $\rho=Z^2+\cdots$. At a prime of good reduction for this integral Weierstrass equation, a point of the cyclic group lies in the kernel of reduction (the formal group) precisely when its $\rho$ has positive valuation, including the identity by convention.

\begin{lemma}\label{rank}
There exist an even positive integer $m$ and a point $P\in E(F)$ of infinite order such that $[m]E(F)=\Z P$ and $\vp(Z(P))>1$ at every place over $2,7,11$.
\end{lemma}
\begin{proof}
We recall the descent. The ring of integers $\OO_F=\Z[\sqrt2]$ is a principal ideal domain by Minkowski's bound $\sqrt{8}/2<2$. By the unit theorem, $\OO_F^\times/\OO_F^{\times2}$ has order four; the units $-1$ and $1+\sqrt2$ realize all four pairs of signs. Hence every totally positive unit is a square. For the two-isogenous curve $E':y^2=x^3+4d_0^2x$, the two descent images in $F^\times/F^{\times2}$ have product of sizes $4\cdot 2^{\operatorname{rank}E(F)}$ by the usual two-isogeny descent \cite[Chapter X]{Silv}.

The image on $E$ consists of the square classes of the nonzero abscissas, together with the classes of the identity and $(0,0)$. The field norm of $d_0$ is $7$, so $(d_0)$ is a prime ideal. Also $d_0$ is positive at both embeddings. At a prime ideal not dividing $d_0$, if the order of an abscissa $x\ne0$ is nonzero, the two terms $x^3$ and $-d_0^2x$ have distinct orders, and their minimum has the parity of the order of $x$. Hence that order is even. Thus the image is contained in the group of eight classes generated by the units and $d_0$. It contains the four classes $1,-1,d_0,-d_0$, from the identity and the three nonidentity two-torsion points $(0,0),(d_0,0),(-d_0,0)$ in $E(F)$. Put $v=-5+4\sqrt2$. Then $v^3-v=-8d_0$ and $(-d_0v,2\sqrt2\,d_0^2)\in E(F)$. Its abscissa has opposite signs under the two real embeddings, whereas each of $1,-1,d_0,-d_0$ has equal signs. The image, a subgroup of the group of eight classes, therefore has size eight.

On $E'$ a nonzero abscissa is totally positive. Write $\ord_{\pp}$ for the integer-valued prime-ideal order. An odd order $b=\ord_{\pp}(x)$ is impossible unless $3b=b+\ord_{\pp}(4d_0^2)$, since otherwise the two terms on the right of the equation have distinct orders and their minimum is odd. At $(\sqrt2)$ this gives $b=2$, and at $(d_0)$ the only possibility $b=1$ would require $(x/d_0)^2+4=0$ in $\F_7$, impossible. Thus the principal fractional ideal $(x)$ is the square of a fractional ideal. Since the ring of integers is principal, $x$ is a square times a unit; the unit is totally positive and hence a square. The identity and $(0,0)$ give the trivial class as well (the latter has class $4d_0^2$). This proves rank one by the product formula for the two descent images. By the Mordell--Weil theorem, take $m$ even and divisible by the torsion exponent. Enlarge it using the finite indices of the open subgroups with $\vp(Z)>1$ in the compact local groups at the indicated primes. Every point of $[m]E(F)$ has an affine preimage in $E(F)$ under $[m]$: for $O$ one may use $(0,0)$, since $m$ is even.
\end{proof}

Fix the $m,P$ from Lemma~\ref{rank}. Choose $N_i=[n_i]P$ for $1\le i\le3$. Write $\rho(N_i)=r_{2i-1}+r_{2i}\sqrt2$ with $r_j\in\Q$, and put $(r_7,r_8,r_9,r_{10})=(u_1,u_2,u_3,\tau)$. For an integer $i_0\ge0$ from a fixed finite range specified below, define
\[
 T_1=r_1,\quad T_j=T_{j-1}^{12}+r_j^{12}\ (2\le j\le10),\quad
 K=10+\frac{154T_{10}^{1024}}{1+T_{10}^{1024}},\quad A=K^{48+24i_0}.
\]
Write $A=e/d$ in lowest terms, with $e,d>0$. Both are squares, $A\ge10^{48}>2^{150}$, and $A\equiv1$ at $7,11$ since $K\equiv10$ there. Indeed at any odd prime dividing the reduced denominator of $K$, the reduction of $T_{10}$ is a unit of multiplicative order $2048$. Such a prime is $1\bmod2048$. At $2$ the possible denominator factor $2$ cancels with $154$, since an odd unit to the power $1024$ is $1\bmod8$. Thus every prime divisor of $d$ is $1\bmod2048$ (in particular, it exceeds $1000$), and $d\equiv1\bmod56$ because $48+24i_0$ is divisible by $24$ and the denominator of $K$ is prime to $56$.

\begin{lemma}\label{amp}
With $H_*=\max_j\htw(r_j)$, we have
\[
 \htw(A)\ge96H_*-O(1)\ \ \t{and}\ \ 
 H_*\ge\widehat h(P)\|\mathbf n\|_\infty^2-O(1),
\]
where $\widehat h$ denotes the canonical height normalized by $\htw(x(Q))=2\widehat h(Q)+O(1)$.
\end{lemma}
\begin{proof}
For rationals $u/s,v/s$ with $u,v,s\in\Z$, $\gcd(u,v,s)=1$ and $s>0$, write their sum of twelfth powers as $a'/b'$ in lowest terms with $b'>0$. For $uv\ne0$ apply the rational $abc$ inequality with exponent $2$ (\cite[Theorem A, applied to $\mathbb P^1$ with $D=\{0,1,\infty\}$ and the big bundle $\mathcal O(1)$]{Voj}; the finitely many exceptional rational points are absorbed in the constant) to
\[
 b'u^{12}+b'v^{12}=a's^{12}.
\]
The greatest common divisor of the three terms divides $|a'b'|$: a prime dividing both $u$ and $v$ does not divide $s$, and otherwise at least one of the first two terms has valuation $v_p(b')$. With $H=\max(|u|,|v|,s)$ the radical is at most $|a'b'|H^3$. Consequently $H^{12}\ll |a'b'|^3H^6$, giving $\log H\le\htw(a'/b')+O(1)$. In detail, after division by the common divisor the largest term is at least $H^{12}/|a'b'|$. The zero cases are direct. Iterating gives $\htw(T_{10})\ge H_*-O(1)$. The rational function $T\mapsto(10+164T^{1024})/(1+T^{1024})$ has degree $1024$ and no common numerator and denominator root; the usual height formula gives $\htw(K)=1024\htw(T_{10})+O(1)$. Since $\htw(A)=(48+24i_0)\htw(K)$, the first inequality follows, with room to spare. For the second assertion, $\htw(\rho(N_i))\le2H_*+O(1)$, and the canonical height formula \cite[Chapter VIII]{Silv} gives the result, including $n_i=0$ by the chosen convention.
\end{proof}

\subsection{Twelve marks and simple contacts}
Put $\mathcal B_0=\{2^{30i}:0\le i\le5\}$ and $\mathcal J=\{\pm m:m\in\mathcal B_0\}$. Define
\begin{equation}\label{J}
 t_0=\eta,\quad t_1=\eta/A,\quad f(X)=\prod_{m\in\mathcal B_0}(X^2-m^2),
 \qquad J=\prod_{r=0}^1\frac{f(t_r)}{t_r^{14}}.
\end{equation}
Require $t_0t_1J\ne0$. Let $\Sigma$ be a fixed finite set containing $2,7,11$ and the primes dividing the marks in $\mathcal J$ or their nonzero differences.
Write $t_\nu=A_\nu/B_\nu$ in lowest terms with $B_\nu>0$. Put $H'=\htw(t_0)+\htw(t_1)$ and
\[
 m_p=\sum_{\nu=0}^1\left(v_p(A_\nu)+v_p(B_\nu)+
                 \sum_{a\in\mathcal J}v_p(A_\nu-aB_\nu)\right).
\]
Write $\mathcal P_a$ for the primes $p\notin\Sigma$ for which $m_p=1$ and $v_p(A_\nu-a B_\nu)=1$ for one $\nu\in\{0,1\}$. Call these simple contacts. These sets are disjoint. Both slopes are units and $v_p(J)=1$ at each such prime.
\begin{lemma}\label{contact}
There is a fixed nonzero $G\in\Z[X,Y]$ such that if $G(t_0,t_1)\ne0$, then
\[
 \sum_a\sum_{p\in\mathcal P_a}\log p\ge7H'-O(1)\ \ \t{and}\ \ 
 \sum_{p\in\mathcal P_a}\log p\le H'+O(1)\quad(a\in\mathcal J).
\]
\end{lemma}
\begin{proof}
On $\mathbb P^1\times\mathbb P^1$ take the twelve marked fibers in each direction and also the fibers at zero and infinity in both directions. The divisor has simple normal crossings. Its log canonical bundle has bidegree $(12,12)$. Apply \cite[Theorem A]{Voj} over $\Q$ at degree one with $\mathcal O(1,1)$ and tolerance $1/2$. Take $G$ vanishing on the affine part of the exceptional locus. The model away from $\Sigma$ has the marked points, zero and infinity distinct on each factor, so the truncated local contribution is $\log p$ exactly for $m_p>0$, even at a crossing. Outside it the truncated estimate gives
\[
 \sum_{p\notin\Sigma\ \&\ m_p>0}\log p\ \ge\ (23/2)H'-O(1).
\]
On the other hand $\sum_p m_p\log p\le14H'+O(1)$ by bounding the factors defining $m_p$. Since $\mathbf1_{j=1}\ge2\mathbf1_{j>0}-j$ for integers $j\ge0$, primes with $m_p=1$ contribute at least $9H'-O(1)$. Removing zero and infinity costs at most $2H'$. The bound for one mark follows from the two integers $A_\nu-aB_\nu$.
\end{proof}
Allow $0\le i_0\le\deg G$. For any fixed data before this choice, the resulting values of $A$ are distinct since $K\ge10$. At most $\deg G$ make $G(X,X/A)$ identically zero, since each gives a distinct linear factor. This finite disjunction costs no coordinate.

\section{Primes with controlled reduction orders}\label{sec:slope}
For a prime $p\equiv1\pmod8$ with $p\equiv3\pmod7$, write $p=a_p^2+b_p^2$ with $a_p$ odd and $b_p$ even. Define
\[
 d^\pm(p)=(a_p\pm1)^2+b_p^2.
\]
These are the orders of the reductions of $E$ at the two primes of $F$ above $p$, in some order. Indeed $p$ splits in $F$ and $7$ is a nonsquare modulo $p$. The reductions of $E$ are quadratic twists of $y^2=x^3-x$ by the two reductions of $d_0$. Their product is $7$, so the parameters have opposite Legendre symbols, and the two traces are opposite. To see the trace formula, the curve $y^2=x^3-x$ over $\F_p$ has the automorphism $(x,y)\mapsto(-x,\sqrt{-1}\,y)$, defined over $\F_p$. The Frobenius endomorphism commutes with it. By the structure of elliptic-curve endomorphism algebras in finite characteristic (see \cite[Chapter V]{Silv}), the centralizer of $\Q(\sqrt{-1})$ is that quadratic field itself. Thus the Frobenius endomorphism corresponds to a Gaussian integer of norm $p$, so its trace is one of $\pm2a_p,\pm2b_p$. The curve has four rational two-torsion points; hence its group order is divisible by four. Since $p\equiv1\bmod4$, $a_p$ is odd and $b_p$ even, the trace must be $\pm2a_p$. The nonsquare quadratic twist has the opposite trace. Both orders are positive and prime to $p$ for sufficiently large $p$, being divisible by four and less than $2p$.

In this section and Appendix~\ref{appa}, $k=24$ denotes the number of linear forms. Fix a closed axis-parallel box $\mathcal B$ of positive area $V$ not containing the origin, and $Q(x,y)=x^2+\alpha y^2$ with $\alpha$ any positive integer. Let $l_1,\ldots,l_k$ be primitive integral homogeneous linear forms, pairwise independent and positive on $\mathcal B$. Prescribe one class $(x,y)\bmod m_0$ as follows.
\begin{enumerate}
\item $m_0$ is divisible by $56$, all primes up to $1000$, $\alpha$ and all prime factors of the pair determinants.
\item On this class $Q$ and all $l_i$ are units at the primes dividing $m_0$. Each $l_i$ is $1\bmod8$, $3\bmod7$ and different from $-1\bmod\ell$ at each prime $\ell>1000$ dividing $m_0$.
\end{enumerate}
\begin{proposition}\label{prime}
There exists an absolute positive multiple $C_0$ of $14$ such that for arbitrarily large $N$ some integer pair in $N\mathcal B$ in this class gives primes $Q,p_i=l_i$ satisfying, for every choice of signs of the odd coordinates,
\begin{equation}\label{order}
 \gcd\big(\lcm_i d^+(p_i),\lcm_i d^-(p_i)\big)\mid C_0 .
\end{equation}
\end{proposition}
The proof is in Appendix~\ref{appa}. Write $D_i=\lcm(d^+(p_i),d^-(p_i))$. Then
\begin{equation}\label{cross}
 \gcd(D_i,D_j)\mid C_0\qquad(i\ne j).
\end{equation}
Indeed at any prime one may orient a maximal valuation at $i$ to the plus side and a maximal valuation at $j$ to the minus side. Also $\gcd(d^+(p_i),d^-(p_i))\mid C_0$. Fix $C=154C_0$.

We use the following consequence of the prime ideal theorem in ray classes (equivalently, of class field theory and the Chebotarev density theorem; see \cite[Chapters VI and VII]{Neu}).
\begin{lemma}\label{ray}
Let $U,V$ be coprime positive odd integers and $m'$ a positive integer. Given a residue class $(a_0,b_0)\bmod m'$ with $Ua_0^2+Vb_0^2$ prime to $m'$, there are arbitrarily large primes $r=Ua^2+Vb^2$ with $(a,b)\equiv(a_0,b_0)\pmod{m'}$.
\end{lemma}
\begin{proof}
Write $\omega=\sqrt{-UV}$ and work in the maximal order of $\Q(\omega)$. The ideal $I=(U,\omega)$ has norm $U$. Indeed, above a rational prime $p\mid U$ the normalized valuation of the ideal is $v_p(U)/2$, the minimum of the valuations of its two generators, and elsewhere it is zero. The local degree formula in this quadratic field gives the absolute ideal norm $\Nm(I)=U$. Let $L=\Z U+\Z\omega\subset I$ and $m''=m'[I:L]$. Refine the class to a residue class modulo $m''$ on which the represented value is coprime to $m''$. At primes dividing $m'$ this is automatic; at each additional prime choose $(a,b)=(1,0)$ or $(0,1)$ according as $U$ or $V$ is a unit there. The Chinese remainder theorem gives the refinement. For a representative $\gamma=Ua_0+b_0\omega$ of the refinement the integral ideal $(\gamma)I^{-1}$ is prime to $m''$. Take a prime ideal $\mathfrak q$ of residue degree one over $\Q$ in its ray class modulo $m''\OO_{\Q(\omega)}$, of arbitrarily large norm. Such prime ideals exist since a ray class has positive prime-ideal density and prime ideals of residue degree two have density zero. By ray equivalence, $\mathfrak q(\gamma I^{-1})^{-1}=(\beta)$ with $\beta\equiv1$ locally modulo $m''$. Hence $\mathfrak q I=(\gamma')$ with $\gamma'=\beta\gamma$, and $\gamma'-\gamma\in m'' I\subset m'L$. Dividing the norm of $\gamma'$ by $U$ proves the claim. This argument allows square factors in $UV$. In passing from the ray class to $\gamma'$, the principal multiplier is $1$ modulo $m''$ locally at the primes of that modulus. At other places $\gamma$ and $\gamma'$ both belong to $I$, which proves the stated lattice congruence.
\end{proof}

\begin{lemma}\label{slope}
Fix a solution $(\mathbf u,w)\in\Z^3\times\Z$ of the right-hand side of \eqref{sourceeq}, take $\mathbf n=\mathbf u$, and fix its $A=e/d$. Infinitely many slopes with both $t_i>100\max\mathcal B_0$ have the following properties.
\begin{enumerate}
\item $J$ has square class $\prod_i p_i$ for twenty-four distinct primes as in Proposition~\ref{prime}. Each is a simple contact, one for every pair of a slope and a mark. Here $R$ is a unit and $p_i\nmid D_j$ for all $i,j$.
\item $\Lambda$ has square class $r q_*$ for distinct further primes $r,q_*\equiv1\bmod8$. At each of these two primes $v_p(\Lambda)=v_p(R)=1$ and $J,1+J^2$ are units.
\item With $j=7\prod_i p_i$, the integers $j$ and $r q_*$ are each squares modulo every prime dividing the other. All selected primes can exceed any given bound. For any fixed $L>0$ we may require $v_2(\eta),v_7(\eta)<-L$ and $\eta\equiv3\bmod11$.
\end{enumerate}
\end{lemma}
\begin{proof}
Abbreviate $U=U_0,V=V_0'$. These are positive, odd and coprime. For $m\in\mathcal B_0$ form
\[
 D_m=Um^2+V,\qquad E_m=Ue^2m^2+Vd^2.
\]
Neither is divisible by $7$ or $11$ since $U\equiv1,V\equiv3,m\equiv1,A\equiv1$ at both primes. Choose $r=Ua^2+Vb_0^2$ by Lemma~\ref{ray} with $r\equiv1\bmod56$ and with $r$ a nonzero square at every odd prime dividing any $D_m E_m$. To see local feasibility take $(1,0)$ at $2,7$. At an odd divisor $\ell$ of a listed value, if $\ell\mid U$, then $\ell\mid d$ and $V\equiv-1$ is a square there by the denominator property of $A$. If $\ell\mid V$ then $U\equiv1/4$. At all other such primes a nondegenerate binary form over the residue field represents every nonzero element. Use the Chinese remainder theorem.

Choose $r$ outside all fixed exceptional primes in the computations below, including the primes dividing $2UVde$ and the numerators or denominators of the nonzero rational values of $J$ and $1+J^2$ at $\eta^2=-V/U$. These values are determined by the already fixed data before $r$ is chosen. Put
\begin{equation}\label{change}
 X=ax-Vb_0y,\qquad Y=b_0x+Uay,\qquad
 UX^2+VY^2=r(x^2+UVy^2).
\end{equation}
Use $\eta=X/Y$. The forms to be made prime are
\[
 X\pm mY\ \ \t{and}\ \  dX\pm emY\ \ \t{with}\ m\in\mathcal B_0.
\]
The two sets of positive marks are disjoint since $A>\max\mathcal B_0$. The forms in $X,Y$ are primitive since $m$ is a power of two and $d$ odd. The transformation has determinant $r$. Its image modulo $r$ is a line on $UX^2+VY^2=0$, different from every marked line since $r$ avoids $D_m E_m$. Therefore the transformed forms are still primitive. Choose a closed box of positive area in the open cone $Y>0$, $X>100A(\max\mathcal B_0)Y$ in the $(x,y)$ plane.

Shrink the box so that every $l_j/l_i$ with $j\ne i$ stays a positive distance from the positive integers. Only finitely many integers are relevant on the initial compact box. Removing finitely many lines leaves an interior point. Since $p_i\asymp N$ and $d^\pm(p_j)=p_j+O(\sqrt{p_j})$, no $p_i$ divides an order for a different index for large $N$. The same-index assertion follows from the order formula.

Use Proposition~\ref{prime} with $\alpha=UV$, adding to the modulus the primes of $de$, all $D_m E_m$ and $r$. Away from $r$ work in $X,Y$ coordinates. The following choices ensure the required units and quadratic symbols.
\begin{enumerate}
\item At $2,7$ take $Y$ zero to high precision and $X$ respectively $1\bmod8$, $3\bmod7$. At $11$ take $(3,1)$. At all other primes not dividing $Ud$ use $(1,0)$.
\item At $\ell\mid d$ with $\ell\nmid V$ take $(0,1)$. Here $\ell\equiv1\bmod2048$. The form values $\pm m,\pm em$ are squares since $e,m$ are squares and $\ell\equiv1\bmod4$. If $\ell\mid d,V$, none of $D_m,E_m$ vanishes there. Take $Y=1$ and avoid $X=0,\pm m$.
\item If $\ell\mid U$ but $\ell\nmid d$, none of the $D_m,E_m$ vanishes there. Take $Y=1$ and avoid the marked lines. All primes in the last two cases exceed $1000$.
\item At $r$ avoid the kernel of \eqref{change} and the at most two lines of $x^2+UVy^2=0$. At every modulus prime above $1000$ rescale by a square unit to avoid $-1$ for every form. This excludes at most twenty-four scalars.
\end{enumerate}

We obtain primes $q_*=x^2+UVy^2$ and $p_i$ as desired. In particular $q_*\equiv1\bmod8$ by \eqref{change}. Primality of $q_*$ gives $\gcd(x,y)=1$. Each slope determines a rational line by \eqref{change}, with at most two primitive vectors. Thus there are infinitely many slopes. Omit finitely many coincidences. We have $\Lambda=r q_*/Y^2$. The expression \eqref{J} gives the identity
\[
 J=\frac{e^2Y^4}{d^{14}X^{28}}
       \prod_{m\in\mathcal B_0}(X^2-m^2Y^2)(d^2X^2-e^2m^2Y^2).
\]
The prefactor is a nonzero rational square and the product consists of the $24$ prime values. Hence $J$ has the asserted square class. By taking $N$ sufficiently large the linear prime values differ from $r$ and from the quadratic prime value $q_*\asymp N^2$. The distinctness of the linear values follows from the choice of box. At a contact prime, $\eta$ reduces to $\pm m$ or $\pm Am$, respectively; $\Lambda$ therefore reduces to $D_m$ or $E_m/d^2$. The prime is chosen away from the numerator and denominator of these fixed nonzero rationals, as well as from those of $1+D_m^2$ and $1+(E_m/d^2)^2$. Thus $v_{p_i}(R)=0$. By the choices above every $p_i$ is a square at all odd divisors of $D_m E_m$. Reciprocity using $p_i\equiv1\bmod8$ gives $(r q_*/p_i)=1$. At $7$ use $Y\equiv0$, $X\equiv3$, and $U\equiv1$ to obtain $r q_*\equiv2\bmod7$, a nonzero square.

At either $r$ or $q_*$ the denominator $Y$ is a unit: at $r$ the image of the chosen vector is a nonzero vector on the isotropic line of $UX^2+VY^2$, while at $q_*$ the change of variables is invertible and $\gcd(x,y)=1$. In both cases $U$ is a unit, so $Y\equiv0$ would imply $X\equiv0$. Consequently $v_p(\Lambda)=1$ there, and $\eta^2\equiv-V/U$. As an even rational function of $\eta$, $J$ specializes there to a fixed nonzero rational number of square class $\prod_m D_m E_m$. Indeed the twelve minus signs and the powers of $U,e,d$ cancel modulo squares. This gives $(j/r)=1$ by the choice of $r$, then $(j/q_*)=1$ by reciprocity from $(r q_*/j)=1$. By the exclusions made in the choice of $r$ and by taking $q_*$ sufficiently large, $J$ and $1+J^2$ are units at both primes. Distinct linear forms cannot have a common sufficiently large prime on a primitive pair, by their determinants. Moreover no $p_i$ divides $XY$: if $p_i$ divided $X$ or $Y$, the contact equation, with coefficients units at $p_i$, would force $p_i$ to divide both, contradicting primitivity of $(x,y)$ and invertibility of \eqref{change} modulo $p_i$. Thus both slopes are units, and exactly one marked difference has valuation one at each $p_i$. This proves the assertion about simple contacts and completes the proof.
\end{proof}

\section{The queries and the reverse implication}\label{sec:query}
\subsection{Two simultaneous square conditions}
Write $\Q^{\times2}$ for the nonzero rational squares. The square class of a nonzero rational number is represented by the signed squarefree integer in that class. The first equation below is the square-denominator test of \cite[Lemma 2.2]{BB}, with the explicit nonzero condition used here. We need control of one more square class in the same variables.
\begin{equation}\label{bb}
 \begin{aligned}
 z_*^2=(1-b)(s^4-b^2)(t^4-b^2),\ 
 \Lambda z_0^2 =(s^2+b)(t^2+b),\  z_*z_0\ne0.
 \end{aligned}
\end{equation}

\begin{proposition}\label{terminal}
Let $b,\Lambda\in\Q^\times$. Solubility of \eqref{bb} in rationals implies $\Lambda>0$ and an even valuation at every pole of $b$. Conversely, assume $0<b<1$, $v_2(b)\ge3$ and all poles of $b$ even. Write $j,k$ for the squarefree representatives of $b,1-b$. Suppose
\begin{enumerate}
\item $j$ has one prime factor $p_*\equiv7\pmod8$ and all others are $1\bmod8$, $k>1$, and $\Lambda\in r q_*\Q^{\times2}$ with distinct primes $r,q_*\equiv1\pmod8$.
\item $j,k,rq_*$ are pairwise coprime, $j$ and $rq_*$ are squares at the prime divisors of each other, and $k$ is a square at $r,q_*$.
\end{enumerate}
Then \eqref{bb} is soluble.
\end{proposition}
\begin{proof}
If $v_p(b)$ is odd and negative, then $v_p(1-b)=v_p(b)$ while each fourth-power difference has even valuation, since $4v_p(s)$ and $2v_p(b)$ cannot agree, and likewise for $t$. This contradicts the first equation. If $b>0$ the second right side is positive. If $b<0$, divide the first equation by the positive quantity $(1-b)(s^2-b)(t^2-b)$ to see the same thing. The nonzero guards matter here.
The proof of sufficiency is in Appendix~\ref{appb}.
\end{proof}

\subsection{One comparison point}
Choose five points
\[
 N_i=[n_i]P\ (1\le i\le3),\qquad H=[h]P,\qquad U=[z]P .
\]
Only the points are chosen as elements of $[m]E(F)$; their integer indices $n_i,h,z$ are not additional variables. Take $u_1,u_2,u_3,w,\eta$ and require
\begin{equation}\label{exact}
 q(\mathbf u,w)=0,\quad
 G(t_0,t_1)\ne0,\quad t_0t_1J\Lambda\ne0 .
\end{equation}
Retain the notation $H'$ for the height sum and put
\[
 V=H-[C]P,\qquad N(a)=N_1+[a]N_2+[a^2]N_3,\qquad
 V_a=U-[C]N(a).
\]
Require $H,V\ne O$. For each mark form the list
\begin{equation}\label{list}
 \DD_a=\left(\rho(H),\,\rho(U),\,\rho(V^\sigma),\,\rho(V_a^\sigma),\,
 \frac{Z(U)}{Z(H)}-u(a),\,\frac{Z(V_a^\sigma)}{Z(V^\sigma)}-u(a)\right).
\end{equation}
Compute the following expressions, requiring every denominator used to be nonzero.
\begin{align}
 g_a&=(t_0-a)(t_1-a),\qquad G_a=\frac{11J}{11J+g_a^2},\qquad
 B(\xi)=\frac{154J}{154J+\xi^4}, \label{selector}\\
 \Psi&=\prod_{a\in\mathcal J}
       \bigg(1-G_a+G_a\prod_{\xi\in\DD_a} B(\xi)\bigg),\qquad
 \Theta=\Tr_{F/\Q}\Psi ,\label{psi}\\
 B_*&=\Theta^2+11R\frac{J}{1+J^2},\qquad
 b=\frac{112J R^4}{B_*^2}.\label{b}
\end{align}
Impose \eqref{bb}. Finally, for each integer $T\ge1$, impose
\begin{equation}\label{cut}
 j\eta\ne i\qquad (i,j\in\Z,\ |i|\le T,\ 1\le j\le T).
\end{equation}
Together these conditions define the query at cutoff $T$. In particular $\htw(\eta)>\log T$. Enlarge $\Sigma$ to include the primes dividing $C$ and those of bad reduction. Enlarging it by any fixed finite set changes only a bounded term in Lemma~\ref{contact}.

\begin{lemma}\label{local}
For a solution of the query, if $p\in\mathcal P_a$ and $v_p(\Lambda)=0$, then $u(a)$ is integral at $p$ and $u(a)\equiv n(a)\bmod p$.
\end{lemma}
\begin{proof}
At each place over $p$, $G_a$ reduces to one and all $G_{a'}$ with $a'\ne a$ reduce to zero. Indeed $v_p(J)=v_p(g_a)=1$ and the other $g$'s are units. Since the extension is unramified, each $B(\xi)$ is integral, reducing to one if $\vp(\xi)>0$ and zero otherwise. If there is no place above $p$ at which all entries of $\DD_a$ have positive valuation, $\Psi$ reduces to zero at every place over $p$, so $v_p(\Theta)\ge1$. Since $v_p(\Lambda)=0$, we have $\lambda_0:=v_p(R)=-v_p(1+\Lambda^2)\le0$. The two terms in $B_*$ have respective valuations at least $2$ and $1+\lambda_0$, so \eqref{b} gives $v_p(B_*)=1+\lambda_0$ and
\[
 v_p(b)=1+4\lambda_0-2(1+\lambda_0)=-1+2\lambda_0 .
\]
This is a negative odd valuation, contrary to Proposition~\ref{terminal}. Thus all six entries have positive valuation at a common place $\pp$.

The first four entries put the four points in the formal group. Write $L=Z(U)/Z(H)$ and $L_a'=Z(V_a^\sigma)/Z(V^\sigma)$. Use $[h]U=[z]H$ and $[h-C]V_a^\sigma=[z-Cn(a)]V^\sigma$. For a formal point $W$ and any $l\in\Z$ the multiplication series has the form $Z([l]W)=Z(W)(l+\varepsilon)$ with $\varepsilon\in\mathfrak m_{\pp}$. This follows from the integral formal group law at a prime of good reduction; it holds at $W=O$ with $\varepsilon=0$. Applying it to both sides of the two identities and dividing by the nonzero parameters of $H$ and $V^\sigma$ gives
\[
 (h+\varepsilon_1)L=z+\varepsilon_2\ \ \t{and}\ \ 
 (h-C+\varepsilon_3)L_a'=z-Cn(a)+\varepsilon_4\ \ \t{with}\ \ \varepsilon_i\in\mathfrak m_{\pp}.
\]
Replacing each ratio by $u(a)$ changes the left side by an element of $\mathfrak m_{\pp}$ because its coefficient is integral. Subtracting gives $(C+\varepsilon_5)u(a)=Cn(a)+\varepsilon_6$. As $p\nmid C$, the coefficient $C+\varepsilon_5$ is a local unit. It follows that $u(a)$ is integral at $\pp$ and that its difference from $n(a)$ lies in $\mathfrak m_{\pp}$. Since $u(a),n(a)\in\Q$, both assertions follow, without assuming integrality of $u(a)$ beforehand.
\end{proof}

\begin{proposition}\label{no}
For each fixed input, at every sufficiently large cutoff all solutions have $\mathbf u=\mathbf n$. In particular, if $P_0=0$ has no zero in $\Z^3\times\N$, all sufficiently large cutoff queries are insoluble.
\end{proposition}
\begin{proof}
If $\mathbf u\ne\mathbf n$, then $u(X)-n(X)$ is a nonzero polynomial of degree at most two. Remove the contacts of its at most two zero marks. Lemma~\ref{contact} leaves weight at least $5H'-O(1)$. Removing also the primes where $v_p(\Lambda)\ne0$ costs at most the logarithm of the product of the absolute numerator and positive denominator of $\Lambda$ in lowest terms, which is at most
\[
 2\htw(\Lambda)\le4\htw(\eta)+2\htw(\tau)+O(1)\le4H'+2H_*+O(1).
\]
Each remaining prime divides the reduced numerator of a corresponding nonzero difference by Lemma~\ref{local}. Hence
\begin{equation}\label{budget}
 H'-2H_*-O(1)\le
 \sum_{a:\,u(a)\ne n(a)}\htw(u(a)-n(a))
 \le36H_*+O(\log(2+H_*)).
\end{equation}
Here $\htw(\Lambda)\le 2\htw(\eta)+\htw(\tau)+O(1)$ follows from $\Lambda=(1+M\tau)(\eta^2+4)-1$, and $\htw(u(a))\le3H_*+O(1)$ and $\log(1+\|\mathbf n\|_\infty)=O(\log(2+H_*))$ by Lemma~\ref{amp}. Since $A=t_0/t_1$, we have $H'\ge\htw(A)\ge96H_*-O(1)$. Combining this with \eqref{budget} bounds $H_*$, as $58H_*\le O(\log(2+H_*))$; then \eqref{budget} also bounds $H'$. This contradicts $\log T<\htw(\eta)\le H'$ for large $T$.

With $\mathbf u=\mathbf n$, \eqref{exact} and the integrality property following \eqref{sourceeq} give $w\in\Z$. Proposition~\ref{terminal} and \eqref{sign} now imply $\tau\ge0$. By \eqref{sourceeq}, this gives a zero of $P_0$ in $\Z^3\times\N$, proving the second assertion.
\end{proof}

\section{Constructing one point for all contact primes}\label{sec:true}
\begin{lemma}\label{crt}
Let $\mathbf u=\mathbf n$ and take sufficiently large primes from Lemma~\ref{slope}. Put $c_i=n(a_i)$ for the mark $a_i$ at $p_i$. One can choose integers $h,z$ with $h\ne0,C$ such that for every $i$ all entries of $\DD_{a_i}$ have positive valuation at some place above $p_i$.
\end{lemma}
\begin{proof}
By \eqref{order} we can choose $h>C$ satisfying
\begin{equation}\label{hcrt}
 h\equiv0\pmod {d^+(p_i)}\ \ \t{and}\ \ h\equiv C\pmod{d^-(p_i)}.
\end{equation}
Choose the place above $p_i$ where $E$ has order $d^+(p_i)$. There $E^\sigma$ has order $d^-(p_i)$, so $H,V^\sigma$ belong to the formal groups. Choose an integer $B_i$ greater than both valuations of the nonzero parameters $Z(H), Z(V^\sigma)$. Require
\begin{equation}\label{zcrt}
 z\equiv h c_i\pmod{D_i p_i^{B_i}} .
\end{equation}
For two different indices the gcd of the moduli divides $C_0$ by \eqref{cross} and $p_i\nmid D_j$ for all $i,j$. This gcd must also divide $h(c_i-c_j)$. Indeed, for any prime divisor of $\gcd(D_i,C)$, write $\alpha$ for its order in $D_i$ and $\beta$ for its order in $C$. One of the two congruences in \eqref{hcrt} makes $h$ congruent to $0$ or $C$ modulo this prime to the power $\alpha$. Thus $h$ is divisible by the prime to the power $\min(\alpha,\beta)$, proving $\gcd(D_i,C)\mid h$. This proves compatibility.

Choose $z$ by the Chinese remainder theorem. Both $[D_i]P$ and $[D_i]P^\sigma$ lie in their formal groups at the chosen place. Multiplication by $p_i$ increases the depth by at least one. Thus
\[
 U-[c_i]H=[z-hc_i]P\ \ \t{and}\ \ 
 V_{a_i}^\sigma-[c_i]V^\sigma=[z-hc_i]P^\sigma
\]
have depth at least $B_i+1$. By integrality of formal addition the numerator parameters differ from those of the indicated multiples by terms of valuation at least $B_i+1$, greater than the denominator valuations. For a nonzero formal point $W$, we have 
$$Z([c_i]W)/Z(W)\equiv c_i \pmod{\pp}.$$ Both required ratios therefore reduce to $c_i$, including when $c_i=0$.
\end{proof}

\begin{proposition}\label{yes}
If $P_0=0$ has a zero in $\Z^3\times\N$, every cutoff query has a rational solution.
\end{proposition}
\begin{proof}
Take an integral solution of the right-hand side of \eqref{sourceeq} and set $\mathbf n=\mathbf u$. Choose $i_0$ so that $G(X,X/A)$ is not identically zero. Use Lemma~\ref{slope} to avoid its finitely many roots and the finite set excluded by \eqref{cut}, with contacts outside $\Sigma$. Take $H,U$ from Lemma~\ref{crt}. We check Proposition~\ref{terminal}.

At the chosen place above $p_i$, $G_{a_i}$ reduces to one, all other $G_a$ to zero, and all selected $B(\xi)$ to one. At the other place above $p_i$ each $B(\xi)$ reduces to zero or one, and the selectors have the same reductions as at the chosen place. Thus $\Theta$ reduces to one or two, $B_*$ is a unit and $v_{p_i}(b)=1$.

At $2,7$ write $\nu_i=-v_p(t_i)$. Both can be made large since their difference is fixed. Then
\[
 v_p(J)=2(\nu_0+\nu_1),\quad
 v_p(R)=2\nu_0,\quad
 v_p(G_a)=4(\nu_0+\nu_1).
\]
At every place over $2,7,11$, the valuation of $154J$, normalized by $v_p(p)=1$, is an odd integer ($J$ is a unit at $11$). The ramification index is at most two, so $4\vp(\xi)$ is an even integer or infinite. The two denominator terms cannot cancel at the valuation level, and each $B(\xi)$ is integral regardless of the individual ratios. This explains the fourth power in \eqref{selector}. At $2,7$, the displayed orders of the $G_a$ and the integrality of the $B(\xi)$ give $\vp(\Psi-1)\ge4$ at every place above $p$, provided the poles are sufficiently deep. Taking the trace gives $\Theta\equiv2\bmod p^4$. The term $11RJ/(1+J^2)$ has arbitrarily large positive valuation, so $v_2(B_*)=2$ and $v_7(B_*)=0$. Formula \eqref{b} now gives $v_2(b)\ge3$ and $v_7(b)>0$.

At $11$ both slopes reduce to three and the positive marks to one, so $g_a$ is a unit and $G_a$ reduces to zero. Modulo 11 we have
\[
 \Lambda\equiv1,\quad R\equiv1/2,\quad J\equiv 8^{12}/3^{28}\equiv4,
 \quad \Theta\equiv2,\quad B_*\equiv4,\quad b\equiv10.
\]
As $1-b\equiv2\pmod{11}$ and $(\f 2{11})=-1$, the number $1-b$ is a quadratic nonresidue modulo $11$. At $r,q_*$ the second term of $B_*$ has valuation one and the first has even or infinite valuation. Hence $v_p(B_*)\le1$, $v_p(b)\ge2$ and $1-b$ is a square unit.

Over the reals $0<J<10^{-4}$, $g_a^2>1$ and $0<G_a\le11J$. Under either embedding $0<B(\xi)\le1$. The denominators are nonzero and, since $0<R\le1/2$, we have
\[
 \Theta\ge 2(1-11J)^{12}>1,\qquad
 B_*>1,\qquad 0<b\le112J/16<1.
\]
This estimate places no archimedean restriction on $U$.
Finally $b$ has squarefree representative $j=7\prod_i p_i\equiv7\bmod8$ since $112=16\cdot7$ and $R^4/B_*^2$ is a square. At every prime dividing $j$ we have proved $v_p(b)>0$, so $b$ has no odd negative valuation. The squarefree representative $k$ of $1-b$ exceeds one by the test at $11$. Since $v_p(b)>0$ for all $p\mid j$, we have $\gcd(j,k)=1$. At $r,q_*$, the number $1-b$ is a square unit, so $k$ is prime to both primes and is a square modulo each. Lemma~\ref{slope} gives $\gcd(j,rq_*)=1$ and the mutual square conditions for $j,rq_*$. All the hypotheses of Proposition~\ref{terminal} are now verified. This proves \eqref{bb} and completes the construction.
\end{proof}

\section{The seventeen coordinates}\label{sec:count}
Represent each of the five points by an affine preimage under $[m]$, as in Lemma~\ref{rank}. Each abscissa $x=u_0+v_0\sqrt2$ costs two rational coordinates. Write $x^3-d_0^2x=G_0+G_1\sqrt2$, computed by splitting in the basis $1,\sqrt2$. If $G_1\ne0$, the ordinate is given exactly by
\[
 r^4-G_0r^2+G_1^2/2=0,\qquad y=r+\frac{G_1}{\sqrt2\,r},\qquad r\in\Q .
\]
The quartic is separable: $G_1\ne0$ implies that its constant term is nonzero and $G_0^2\ne2G_1^2$, since $G_0,G_1$ are rational. If $G_1=0$, use $y=r$, $r^2=G_0$ or $y=r\sqrt2$, $r^2=G_0/2$, retaining only the zero root for $G_0=0$. This exhausts the cases by squaring in $F$. Inversion of $a_0+a_1\sqrt2$ uses its conjugate divided by $a_0^2-2a_1^2$ with the latter nonzero.

All group operations have finite rational charts. For addition use the secant slope at distinct abscissas and $(3x^2-d_0^2)/(2y)$ for doubling at nonzero ordinate. For slope $\lambda$ the output is $x_3=\lambda^2-x_1-x_2$, $y_3=\lambda(x_1-x_3)-y_1$. Include identity and opposite-point cases, including doubling at zero ordinate. Fixed multiples use repeated addition. Keep all denominators as nonzero conditions. The two final square roots are $z_*,z_0$ from \eqref{bb}, dividing the second radicand by $\Lambda$. Their radicands may involve preceding choices.

\begin{lemma}\label{compile}
Let a finite system of tests depend on a tuple of free rational coordinates and on successive rational roots of monic polynomials of bounded degrees. Suppose that its coefficients and equality and nonvanishing tests are rational functions on finitely many charts. The existence of such roots satisfying the tests can effectively be expressed by the vanishing of one polynomial with integer coefficients in the free coordinates and one additional rational coordinate.
\end{lemma}
\begin{proof}
Distribute finite disjunctions. At any specialization of the free coordinates start with $\Q$ and successively adjoin roots in finite reduced $\Q$-algebras. These are finite products of number fields, and a homomorphism to $\Q$ corresponds exactly to a rational tuple of the roots. To remove repeated roots divide each monic polynomial by its monic gcd with its derivative on each field factor. No field factorization is needed. Multiplication by an element splits the algebra into its kernel and its image, the factors where that element vanishes and where it is invertible. Use this at each leading coefficient in the Euclidean algorithm, and also for the equality and nonvanishing tests. Invert denominators only on the surviving factors. Discard dimension zero. In this application the dimension on each branch is at most $(\deg_w q)4^5\,2^2$.
These operations are uniform. Branch on ranks and nonzero minors of the multiplication matrices. Bases, units, products on the retained factors and inverses are found by linear equations. Hence all coefficients are rational functions on finitely many branches specified by polynomial equalities and inequations in the free coordinates.

For clarity, the two rational components of an ordinate are the actual coordinates used for evaluation. On a finite factor the symbols for these components remain separate, with conjugation acting only on the formal basis $1,\sqrt2$. On a rational specialization a nonzero element of $F$ has nonzero norm. Thus localizing by that norm is exact for rational tuples, even if extra geometric components are discarded.

In positive dimension $d'$ with basis $e_1,\ldots,e_{d'}$, choose $\sum_j b^{j-1}e_j$ for an integer $1\le b\le1+(d'-1)\binom{d'}2$. Any two geometric points collide for at most $d'-1$ choices since they differ on some basis element. Keep the branches on which the multiplication characteristic polynomial has nonzero discriminant. A rational root then gives a unique geometric point fixed by Galois, hence a rational tuple, and conversely.

For each such characteristic polynomial use two branches, corresponding to the original primitive element and to its translate by $1$. If a rational root exists, at least one of the two branches has a nonzero rational root. Write the resulting monic polynomial as $P(X)=X^{d'}+\sum_{j=1}^{d'}(N_j/B)X^{d'-j}$. Clear denominators in all branch equalities and inequations, including their denominators among the nonzero guards. Denote by $H_0$ the product of all the resulting nonzero polynomial guards, including coefficient denominators. Put
\[
 \Phi(Y)=1+\sum_{j=1}^{d'}N_j B^{2j-1} H_0^j Y^j.
\]
This is $1$ if $BH_0Y=0$. Otherwise it equals $(B^2H_0Y)^{d'}P(1/(B^2H_0Y))$. For each branch add the square of $\Phi(Y)$ to the squares of all branch equality polynomials. This sum is zero over $\Q$ exactly when all the guards and equalities hold and the required nonzero rational root exists. Multiply the sums over all branches, using the same $Y$ in each, and clear numerical denominators. An empty disjunction gives $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Adjoin $w$ first as a root of $q(\mathbf u,w)$ divided by its constant leading coefficient in $w$. Lemma~\ref{compile} applies even on specializations with multiple roots. The quantities $\tau,A,\Lambda$ can then be evaluated, using the point charts where needed. Keeping $w$ free gives the intermediate count for comparison.
\begin{center}
\begin{tabular}{lrr}\toprule
Rational coordinates & Free $w$ & Encoded $w$\\\midrule
Preimage abscissas for $N_1,N_2,N_3$ &6&6\\
Preimage abscissas for $H,U$ &4&4\\
$u_1,u_2,u_3$ &3&3\\
$w$ &1&0\\
$\eta$ &1&1\\
$s,t$ &2&2\\
Common root $Y$ &1&1\\\midrule
Total &18&17\\\bottomrule
\end{tabular}
\end{center}
Suppose that $\HTP_{17}(\Q)$ were decidable. Given an arbitrary $P_0\in\Z[x_1,x_2,x_3,t]$, first decide the constant case and otherwise form $q$ as in \eqref{shear}. Run in parallel a search for a zero of $P_0$ in $\Z^3\times\N$ and successive applications of the assumed decision algorithm to the cutoff queries for $T=1,2,\ldots$. Each query is effectively converted into one integer polynomial in the seventeen rational coordinates just counted. If the search finds a mixed integral zero, return yes. If the decision algorithm reports that a query is insoluble, return no; Proposition~\ref{yes} ensures that this answer is correct. One of the two processes terminates, by the enumeration of $\Z^3\times\N$ and Proposition~\ref{no}. The fixed $m,P,C,G$ are finite data that can be built into a machine; no effective threshold for the prime asymptotic or height bound is required. This decides the mixed decision problem of \cite[Theorem 1.1, (1.1)]{SunXie}, a contradiction.
\end{proof}
\appendix
\section{The fixed box and the sieve for reduction orders}\label{appa}
\subsection{Prime values}
Let $\sigma_\ell$ be the Haar measure (with $\Z_\ell^2$ of measure one) of the set of pairs satisfying the prescribed residue class modulo the $\ell$-part of $m_0$ and for which all $l_i,Q$ are units in $\Z_\ell$. There is no residue class restriction when $\ell\nmid m_0$. Write
\[
 \mathfrak S=\prod_\ell\frac{\sigma_\ell}{(1-1/\ell)^{k+1}}\ \ \t{and}\ \ 
 B_N=\frac{V\mathfrak S N^2}{(\log N)^{k+1}}.
\]
Outside $m_0$, $\sigma_\ell\ge1-(k+2)/\ell$, since each linear form has at most one excluded line and the quadratic form at most two. Except at finitely many primes these lines, when present, are distinct: for a line from a linear form and one from $Q$, the exceptional primes divide a fixed nonzero value of the positive definite form on a generator of the linear kernel. Counting excluded lines gives a normalized factor $1-\chi_{-\alpha}(\ell)/\ell+O_k(\ell^{-2})$ apart from finitely many primes, with $\chi_{-\alpha}$ the quadratic field character. Thus $\mathfrak S$ converges in prime order to a positive number, by the convergence of the prime sum of the nonprincipal quadratic character divided by $\ell$ and the positivity of the finitely many prescribed local factors. Before imposing \eqref{order} the count is
\begin{equation}\label{count}
 (\tfrac12+o(1))B_N .
\end{equation}
To determine the normalization, substitute the prescribed progression in the main-term calculation \cite[Proposition 4.1]{AW}. The norm has integral generator $\sqrt{-\alpha}$ and two separate affine polynomials. The area factor $m_0^{-2}$ is included in the local measures. For example, at a prime power $p^e\Vert m_0$, substituting the progression makes all the unit restrictions automatic. The resulting local factor must then be multiplied by $p^{-2e}$ from the change of area, exactly as in $\sigma_p$. The product $\mathfrak S$ and the constant $1/2$ in \eqref{count} refer to unweighted prime values. The logarithms of the linear and quadratic values are $\log N+O(1)$ and $2\log N+O(1)$ respectively. Higher prime powers in a linear form contribute $O_{\rm data}(N^{3/2}(\log N)^{k+1})$ even with logarithmic weights. The subscript denotes dependence on the forms, $\alpha$, the fixed box or test function, and the congruences.

We justify the restriction to a fixed box. Although \cite[Remark 9.6]{AW} mentions a restriction to a convex region, the formula in Theorem A as stated is for a full norm disk. We need a fixed-box asymptotic with its area factor, not just existence in a convex region. We give details since we need a lower bound proportional to area. Take $X$ a sufficiently large fixed multiple of $N^2$ and use the decomposition in \cite[Section 4]{AW} for $Q\le X$. Write $L=\Q(\sqrt{-\alpha})$ and $\gamma=x+y\sqrt{-\alpha}$ in the original coordinates. In the prescribed progression an integral principal ideal has at most one such generator. Indeed if two generators give the same ideal, their ratio is an algebraic integer unit congruent to $1$ modulo $7\OO_L$, since their common residue class is invertible there ($Q$ is prime to $7$). Any nonidentity unit $u$ in an imaginary quadratic field has $0<\Nm(u-1)\le4$, so it cannot be congruent to $1$ modulo $7\OO_L$.

On the full disk the linear prime weights are interpreted on absolute values, as in \cite{AW}. All forms are positive on our box. For the Cram\'er term of the decomposition put $w_0=\exp((\log X)^{1/(10k)})$. For a fixed smooth radial test function, the main-term calculation of \cite[Proposition 4.1]{AW} and partial summation give the area asymptotic for the Cram\'er term. The model level may be held fixed at $w_0$ as the disk radius varies over a fixed compact interval of positive multiples of $N$, since the main-term argument uses only the bounds on its logarithm and the moduli in the character expansion. The map $(x,y)\mapsto(x,\sqrt\alpha y)$ has constant Jacobian, so angular averaging preserves the integral in $(x,y)$ coordinates. We show cancellation for each nonzero angular mode of the Cram\'er term, and then show that all the balanced terms, including their radial modes, are negligible.

Here is a direct check that every fixed nonzero angular mode $(\gamma/|\gamma|)^h$, with $h\in\Z\setminus\{0\}$, contributes $o(X/\log X)$ to the Cram\'er term with the fixed smooth radial weight. Expand the single condition that no prime up to $w_0$ divides $\prod_i l_i$. Stop inclusion-exclusion before $H=\lceil C_k\log\log X\rceil$ prime factors. By the binomial identity for the partial alternating sum, the absolute error before normalization is bounded, by a Bonferroni inequality, by the sum over all $H$-element sets of primes of their simultaneous divisibility counts, ignoring primality of $Q$. For a squarefree product $d$ of those primes at most $k^H d$ residue pairs modulo $d$ are excluded simultaneously, since each prime gives at most $k$ lines. Thus, with a constant also depending on the fixed radial test function, the error is
\[
 \ll X\,\frac{(k\sum_{p\le w_0}1/p)^H}{H!}
       +X^{1/2+o(1)}\ll X(\log X)^{-k-4}
\]
for large fixed $C_k$, by counting lattice points class by class and using $w_0^H=\exp(o(\sqrt{\log X}))$. The factor in the product of the $k$ Cram\'er weights is $O((\log w_0)^k)$; hence the error after normalization is $o(X/\log X)$.

In each retained term the residue conditions on $\gamma$ are periodic modulo $m_0 d [\mathcal O_L:\Z[\sqrt{-\alpha}]]\mathcal O_L$. Restrict to units modulo this ideal, losing only primes dividing its norm. Expand in residue characters. Summation over the units of $\mathcal O_L$ eliminates characters incompatible with the angular mode. Each remaining product defines a character on principal ideals prime to the modulus. Extend it to all fractional ideals prime to the modulus, and use orthogonality of class group characters to restrict the resulting sum to integral principal ideals. Such extensions exist since the circle is divisible. The total number of characters and terms is $\exp(o(\sqrt{\log X}))$ and the residue coefficients have modulus at most one. The extended Hecke characters have nonzero angular frequency $h$. The total moduli are $\exp(o(\sqrt{\log X}))$, so both the principal and exceptional-character terms in \cite[Theorem 3.2]{AW} vanish. Partial summation (dividing the prime-ideal von Mangoldt weights by $\log\Nm(\mathfrak p)$) on a fixed annulus gives a bound $O(X\exp(-c'\sqrt{\log X}))$ per character for some $c'>0$, including the removal of prime powers and inert primes, whose contribution is $O(X^{1/2}\log^2 X)$. This proves the claimed cancellation.

\smallskip\noindent\textit{Localization of the error terms.}
We give the transfer argument for the error terms of \cite[Section 4]{AW}. The disk estimate alone does not imply angular cancellation. In particular one cannot apply the statement of \cite[Proposition 4.2]{AW} directly to a new weight. We use the Type I argument in its proof and the unmodified Type II estimate. Take a fixed smooth function $F(\gamma/N)$ supported strictly inside the disk and away from its centre. For Type II we need only
\[
 F(\gamma/N)=g(Q/N^2)(\gamma/|\gamma|)^h\ \ \t{with}\ 
 g\in C_c^\infty((0,\infty))\ \t{and}\ h\in\Z.
\]
We take $X=c_0N^2$ with $c_0$ larger than the upper endpoint of the support of $g$.

Let $w_j$ be the ideal weight defined in \cite[(6.4)]{AW} after substitution of our progression. On a represented ideal it is a product of $k$ functions of the $l_i$, each divided by $\log X$: the first $j-1$ use the Cram\'er model, the $j$-th uses the difference of the von Mangoldt function and that model, and the others use the von Mangoldt function. It vanishes on other ideals. Uniqueness of the generator in our class, proved above, is essential for this description. Write $w_{j,F}=w_j F$ using that generator. All weights below are supported on norm at most $X$.

\smallskip\noindent\textit{Type II.}
Let $\gamma_0$ represent the prescribed residue modulo $7\OO_L$. On the subgroup of principal fractional ideals with a generator $\xi\equiv1\bmod 7\OO_L$ locally above $7$, the rule $(\xi)\mapsto(\xi/|\xi|)^h$ is well defined by the unit argument. Extend it to a unitary character $\chi$ on fractional ideals prime to $7$. On the support of $w_j$, we have
\[
  (\gamma/|\gamma|)^h
  =(\gamma_0/|\gamma_0|)^h\,\chi((\gamma))/\chi((\gamma_0)).
\]
Fourier inversion of $v\mapsto g(e^v)$ expresses $g(Q/N^2)$ as an absolutely integrable superposition of $(Q/N^2)^{it}$. Thus in the bilinear sum each of the two ideal coefficients is multiplied by $\chi(\mathfrak a)\Nm(\mathfrak a)^{it}$ in its own variable. Set the coefficients to zero at ideals not prime to $7$. Their bounds do not change. The Type II part of \cite[Corollary 6.6, (6.14)]{AW} applies for every $t$, with a constant independent of $t$. In using the proof of that bound, take the convolution length in (8.24)--(8.26) to be $8$ rather than $5$, so that the power-of-two condition of the concatenation lemma is satisfied; the estimates of \cite[Lemma 8.1]{AW} there allow this choice. Integration costs only a fixed Fourier $L^1$ norm.

\smallskip\noindent\textit{Type I.}
Here the inner ideal has no free coefficient. We give the point in the proof of \cite[Proposition 6.4, Section 7]{AW} at which the extra weight disappears.

Fix the divisor ideal as in that proof. In each ideal class the generator coordinates are an affine linear function $T(v)$ of the two lattice coordinates $v$ for the complementary ideal. The linear part comes from multiplication by the fixed divisor generator. One may sum over all generators of the complementary fractional ideal in its lattice: multiplication by the fixed representative runs through all associates, and the prescribed progression selects at most one. Keep the lattice and progression restrictions. A translated lattice condition is handled by the same finite character expansion as a lattice condition, with constant phases. For divisors of norm in $[D,2D)$ put $R_1=\sqrt{X/D}$. Before Fourier inversion, remove the hard norm cutoff from the individual factors and sum over a containing box of side $O_{\rm data}(R_1)$ instead. This is exact for the smoothly weighted sum since $F$ vanishes off the original disk. All arguments in these extended sums have absolute value $O_{\rm data}(\sqrt X)$; the one-variable factors are understood on a sufficiently large fixed multiple of this interval. The size follows by multiplicativity of the norm and the fixed ideal class representatives. Now invert $F$ in the two real coordinates. By the triangle inequality for the sum of absolute values over divisor ideals, it suffices to treat $e(\xi\cdot(x,y)/N)$ uniformly for $\xi\in\R^2$, where $e(v)=\exp(2\pi i v)$, by absolute integrability of the transform. Put $\phi(v)=\xi\cdot T(v)/N$. Choose an index $i\ne j$, set $L_i(v)=l_i(T(v))$, and let $P(v)$ denote the product of the other normalized factors on the resulting domain $\mathcal V$. For the normalized $i$-th factor $f_i$, Cauchy--Schwarz on the fibers gives
\[
 \left|\sum_{v\in\mathcal V}f_i(L_i(v))P(v)e(\phi(v))\right|^2
 \le \bigg(\sum_{a\in L_i(\mathcal V)}|f_i(a)|^2\bigg)
   \sum_a\bigg|\sum_{\substack{v\in\mathcal V\\ L_i(v)=a}}
            P(v)e(\phi(v))\bigg|^2 .
\]
Write $L_i^0,\phi^0$ for the linear parts. The second factor on the right is
\[
 \sum_{L_i^0(u)=0} e(-\phi^0(u))
 \sum_{v\in\mathcal V\cap(\mathcal V-u)}
           P(v)\overline{P(v+u)} .
\]
Taking absolute values of the inner correlations removes the phase exactly, with no dependence on frequency, divisor or displacement. This yields the same majorant, with the same displacement ranges, as in the passage from \cite[(7.23)--(7.26)]{AW}. In particular both endpoints are restricted to the box and the prescribed lattice coset. The first factor has the same $O_{\rm data}(\sqrt X)$ bound. The preliminary class and gcd decompositions there use only absolute bounds. In the subsequent differences keep all translated box restrictions: their intersection is again a product of intervals, possibly empty. Translated cosets of the same lattice are either disjoint or equal. Splitting fixed congruences into residue classes gives coordinate intervals in each class after rescaling. For general $\alpha=a_0^2 n$ with $n$ squarefree, the coordinate $a_0 y$ in the basis $1,\sqrt{-n}$ has another fixed lattice condition; hence the nonsquarefree case uses the same reductions.

Here is a direct check of uniformity in the endpoints at the step from \cite[(7.28)--(7.30)]{AW}. Clear the fixed lattice denominators and split fixed congruences into residue classes. The final sum has the form
\[
 \sum_{u\in I_1,\,v\in I_2} H(b_1 u+b_2 v+b_0)\ \ \t{with}\ \  |I_i|\ll_{\rm data} R_1,
\]
where $I_1,I_2$ are integer intervals and $H$ is the iterated multiplicative difference of the normalized balanced factor $f_{jj}=(\Lambda_{\mathrm{vM}}-\Lambda_{\mathrm{Cr}})/\log X$, where $\Lambda_{\mathrm{vM}}$ denotes the von Mangoldt function and $\Lambda_{\mathrm{Cr}}$ its Cram\'er model at level $w_0$. Let $B=\max(|b_1|,|b_2|)$ and $g_1=\gcd(b_1,b_2)>0$. We have $B\asymp_{\rm data}\sqrt D$ by invertibility of multiplication in the imaginary quadratic field. We may restrict to the gcd bounds in \cite[(7.19)--(7.20)]{AW}, so $g_1\ll_{\rm data}\delta^{-O(1)}$ when arguing from a lower bound $\delta X$. Here $\delta\in(0,1]$ is the relative lower-bound parameter in that argument. For $K_I(t)=\sum_{n\in I} e(nt)$, we have
\[
 \int_0^1 |K_{I_1}(b_1 t)K_{I_2}(b_2 t)|\,dt
 \ll_{\rm data} (1+R_1 g_1/B)\log^2(2X).
\]
Indeed, take $|b_1|=B$ and write $t=(j+v)/B$, $0\le j<B$, $0\le v<1$. For fixed $v$ the second arguments modulo one form a translated grid of $B/g_1$ points repeated $g_1$ times. The geometric sum bound gives a sum $\ll_{\rm data}g_1 R_1+B\log(2B)$ on this grid with multiplicities. Integrate the first factor using its logarithmic $L^1$ bound and divide by $B$.

Thus if the final sum has modulus $\ge\delta^{O(1)}R_1^2$, Fourier inversion and $D\le\sqrt X$ give $\sup_\xi|\sum_n H(n)e(n\xi)|\gg_{\rm data}\delta^{O(1)}\sqrt X/\log^2(2X)$. Here the undifferenced factor is extended by zero outside an interval of size $O_{\rm data}(\sqrt X)$ containing all arguments. The normalized Fourier supremum is bounded by a constant times the normalized $U^2$ norm, by embedding the modulated sequence in a cyclic group large enough to avoid wraparound and using phase invariance of $U^2$. This gives the lower bound for the $U^2$-norm that replaces the step (7.30) of \cite{AW}, allowing fixed logarithmic losses. To be precise, the normalized $U^2$-norm is the one in \cite[(3.11)]{AW} on an interval of length a sufficiently large fixed multiple of $\sqrt X$, so that zero extension and embedding into a cyclic group change the normalization by at most a fixed factor. We use the linearization in \cite[(7.31)--(7.36)]{AW}, keeping index $j$ as the balanced factor. In particular the shifts remain the same, since the linear parts of the forms have not changed. We explain a modification of the concatenation argument that avoids needing a three-fold convolution bound at divisor norms close to $X^{1/2}$.

Fix $0<\epsilon<1/100$ and restrict to $D\le X^{1/2-\epsilon}$. To obtain any prescribed logarithmic saving, it suffices to argue from a lower bound with $\delta=(\log X)^{-B_1}$ for a fixed $B_1>0$. Put $H=\lfloor X^{1/2}/D\rfloor$; multiplying $H$ and $D$ by fixed positive constants in what follows does not change the estimates. After clearing fixed denominators the parameter $t$ of (7.31) is a positive integer of size $O_{\rm data}(D)$: it is a positive definite quadratic norm, never zero for a nonzero divisor generator. The gcd truncation made in \cite[(7.19)--(7.20)]{AW} fixes each gcd to a value $O_{\rm data}(\delta^{-O(1)})$; hence, for each divisor generator, the fiber displacement for each removed form is an integer multiple of a primitive vector of length $\gg_{\rm data}\delta^{O(1)}\sqrt D$. The divisor bound for the multiplicities of such norms and Cauchy--Schwarz in (7.33) yield the analogue of (7.35), with lower bound $(\delta/\log X)^{O(1)}$. The shifts of the balanced form are $M_{ji}th_i$, with $M_{ji}\ne0$ fixed on the gcd class, $|M_{ji}|\ll_{\rm data}1$, and $|h_i|\ll_{\rm data}\delta^{-O(1)}H$. These assertions follow by taking the determinant of the two coefficient rows after multiplication by the divisor generator, as in \cite[Lemma 7.1]{AW}. Enlarge all the shift intervals to $[-H_1,H_1]$ with $H_1=\lceil c_1\delta^{-c_2}H\rceil$, where the fixed constants $c_1,c_2>0$ are large enough to contain twice the respective displacement bounds, with a fixed positive exponent chosen in terms of the number of forms. The averages of the nonnegative fourth powers of the $U^2$-norms lose at most a fixed power of $\delta$. The difference of two uniform integers on $[-H_1,H_1]$ has mass $\gg1/H_1$ at each permitted displacement. Thus, expanding the $U^2$-norm and using coupled differences, we obtain (7.36) with lower bound $(\delta/\log X)^{O(1)}$ and measures $\mu_{i,t}$ uniform on $\{M_{ji}t h:h\in\Z,\ |h|\le H_1\}$, $i\ne j$. The average over $t$ is over the positive integers $t\le cD$ for some constant $c$ depending only on the fixed data. The rational constants $M_{ji}$ have denominators bounded by $O_{\rm data}(\delta^{-O(1)})$. If necessary, dilate the argument by a common multiple of these denominators of size $O_{\rm data}(\delta^{-O(1)})$, extending the undifferenced function by zero at the newly introduced lattice points. Then the shifts are integers. This dilation and the consequent enlargement of the ambient interval affect normalized Gowers norms by at most fixed powers of $\delta$: a cube with nonzero product for the dilated function must have its base point and all its shifts in the dilated integer lattice. Take the ambient interval sufficiently large to contain the supports and the convolution shifts; the same full cube sums are then normalized by its length. In particular the fixed-order Gowers bound (6.12), applied on the original interval and extended by zero, is still available with arbitrary logarithmic savings when $\delta$ is a fixed negative power of $\log X$.

Here is the convolution estimate used instead of \cite[Lemma 7.3]{AW}. For each fixed $i$, let $\nu$ be the average, over $1\le t\le cD$, of $\mu_{i,t}*\widetilde\mu_{i,t}$, where $\widetilde\mu(x)=\mu(-x)$. Dilation by the same nonzero $M_{ji}$ does not affect collision probabilities, so we may compute with the integer shifts $th$. The measure $\nu$ has mass $O(1/H_1)$ at zero. At a nonzero integer $v$ the number of possible positive $t$ with $v=th$ is at most the divisor function $\mathrm d(|v|)$, and the difference of two independent uniform integers in $[-H_1,H_1]$ has each atom $O(1/H_1)$. Thus
\[
 \nu(v)\ll \frac{\mathrm d(|v|)}{DH_1}\quad(v\ne0),
 \ \ \t{and}\ \ \operatorname{supp}\nu\subset[-O(DH_1),O(DH_1)].
\]
Decompose $\nu=\nu(0)\delta_0+\nu_*$, where $\delta_0$ is the unit mass at zero. The classical bound $\sum_{n\le Z}\mathrm d(n)^2\ll Z(\log(2Z))^3$ gives
\[
 \|\nu_*\|_2^2\ll \frac{(\log X)^3}{DH_1}.
\]
Consequently $\|\nu_*^{*2}\|_\infty\le\|\nu_*\|_2^2$, and the same bound holds for every higher convolution since $\|\nu_*\|_1\le1$. For independent uniform choices $t_1,\ldots,t_m\in[1,cD]\cap\Z$ the mean squared $\ell^2$-norm of $\mu_{i,t_1}*\cdots*\mu_{i,t_m}$ is exactly $\nu^{*m}(0)$. Expanding at the atom zero and noting that $\nu_*(0)=0$, we obtain
\[
 \mathbb E_{t_1,\ldots,t_m}\|\mu_{i,t_1}*\cdots*\mu_{i,t_m}\|_2^2
 \ll_m H_1^{-m}+X^{-1/2}(\log X)^3.
\]
Choose a fixed power of two $m>1/(2\epsilon)$. Both terms are then $O_m(X^{-1/2}(\log X)^3)$. These bounds are invariant under the common dilation, and the enlarged ambient interval has length $O_{\rm data,m}(\delta^{-O_k(1)}X^{1/2})$. The three-fold bound at the longer range is not needed (in fact, when $H$ is only polylogarithmic, the mass of the convolution is supported on at most $(2H+1)^3$ points).

Apply \cite[Lemma 5.5]{GS} (also \cite[Lemma 7.2]{AW}) with this fixed $m$ and $s=k-1$ to the lower bound from (7.36). In its conclusion there are a fixed number of convolution measures, possibly more than $k-1$; the bound just proved holds on average for each of them. By Markov's inequality and the boundedness of the Gowers--Peluse norms, we may discard the exceptional choices where one of these squared norms exceeds $X^{-1/2}(\log X)^{O(1)}\delta^{-O_{m,k}(1)}$, choosing the exponents so the discarded contribution is less than half the lower bound. The support intervals lie in a fixed multiple of the ambient interval after the finitely many convolutions (or a polynomial factor in $\delta^{-1}$ larger interval; zero extension changes the normalization by at most a polynomial factor). Now \cite[Corollary 5.3]{GS}, as in \cite[(7.43)--(7.44)]{AW}, gives a lower bound $(\delta/\log X)^{O_{\epsilon,k}(1)}$ for $\|f_{jj}\|_{U^{c}}$ at some fixed order $c=c(\epsilon,k)$. Taking $\delta$ to be any prescribed negative power of $\log X$ contradicts the arbitrary logarithmic savings in \cite[(6.12)]{AW} at this fixed order. This proves the Type I estimate, with arbitrary logarithmic savings, at level $X^{1/2-\epsilon}$ for each fixed $\epsilon$. It is uniform in the linear phase above, and Fourier integration proves it for the fixed smooth weight. No Type I estimate for arbitrary ideal twists is used.

\smallskip\noindent\textit{Sieve with the shorter Type I range.}
We record the small change in the sieve argument of \cite[proof of Lemma 3.2]{GS} (the sieve cited in \cite[Theorem 6.3]{AW}). Fix the constant $\epsilon$ above. With Type I at $X^{1/2-\epsilon}$ and Type II between $(\log X)^C$ and $X^{3/8}$, both with arbitrarily large logarithmic savings for suitable $C$, the conclusion is
\[
 \sum_{\Nm(\mathfrak p)\le X} w_{j,F}(\mathfrak p)+
 \sum_{\Nm(\mathfrak p\mathfrak q)\le X\atop
                 \mathfrak p\preceq\mathfrak q\ \&\ \Nm(\mathfrak p)\ge Z}
 w_{j,F}(\mathfrak p\mathfrak q)
 \ll_{A,\epsilon,\rm data}X(\log X)^{-A}\ \t{with}\  Z=X^{1/2-2\epsilon}.
\]
Here $\preceq$ is a total ordering of prime ideals by increasing norm, with ties broken arbitrarily, so the second sum counts each unordered pair once, including repetitions. The unit ideal and primes of norm below $Z$ contribute negligibly, since the weights are bounded. Here are the changes required in the proof of that sieve lemma. Use its Buchstab identity (3.4) with $z=Z$, $u=(\log X)^C$, $D=X^{1/2-\epsilon}$ and $y=X^{3/8}$. The first two terms are replaced by the M\"obius sum in (3.7). On $\Nm(\mathfrak d)\le D$ this has arbitrary logarithmic savings by Type I and dyadic summation. In the complementary part, $\mathfrak d$ contains at most one prime factor of norm between $u$ and $Z$. Its small prime factors therefore have product exceeding $D/Z=X^\epsilon$, so their number is at least $\lfloor\epsilon\log X/\log u\rfloor$. The reciprocal-ideal sum in (3.9)--(3.10) is bounded by the corresponding factorial tail of the sum of $1/\Nm(\mathfrak p)$ for $\Nm(\mathfrak p)<u$. By Mertens' bound this is smaller than every fixed negative power of $\log X$. In the third term of (3.4), the part with the smaller prime of norm at least $y$ is $O(Z^2)$ as in (3.13), since $y^3>X$. For smaller prime norm in $[u,y)$, the partition and Type II bounds of (3.14)--(3.20) depend only on $u,y$ and the bound $\log Z\le\log X$; they give arbitrary logarithmic savings without a change in the proof. More precisely, choose the number of intervals to be a sufficiently large fixed power of $\log X$, then request the Type II saving larger still, and choose $C$ sufficiently large for the Type II range and to control short-interval endpoint errors. With equal-norm ties ordered consistently, those errors are covered by the same short-interval ideal counts. One may include the unit ideal term in the initial weight, as it is $O(1)$. Finally $Z^3>X$ and $Z^2<X^{1-\epsilon}$ ensure the rough ideals left by (3.4) are primes and semiprimes as stated. All bounds used here are absolute bounds on the normalized weights or Type I/II estimates with a fixed bounded smooth multiplier; thus no normalization by a possibly small sup norm is necessary.

Remove the $k$ normalizations by $\log X$. Contributions with some actual von Mangoldt factor at a proper prime power are $O_{\rm data}(X^{3/4}(\log X)^{k+1})$ by counting on parallel lines. The same bound covers any such factor at a prime at most $X^{1/100}$. A product of two prime ideals has at most two ordered factorizations. Majorize the remaining summand in absolute value, using either summand at the balanced index. Suppose $a$ of the $k$ factors use the model. Their combined weight is $O_k((\log w_0)^a)$ and the other weights cost $O_k((\log X)^{k-a})$.

Fix one prime ideal $\mathfrak p$ with norm $P$ in
\[
 X^{1/2-2\epsilon}\le P\le X^{1/2+2\epsilon}.
\]
The pairs with $\gamma\in\mathfrak p$ form a lattice of index $P$ for large $X$, since the residue characteristic is prime to the fixed order index. Every nonzero vector has length $\gg_{\rm data}\sqrt P$ by the norm. Hence a reduced basis has both lengths $O_{\rm data}(\sqrt P)$. For a separate sufficiently small fixed $\varepsilon>0$ with $\varepsilon<1/100$ put $z=X^\varepsilon$ and sieve out divisibility by primes up to $z$ of $Q$ and the $k-a$ actual prime factors, and up to $w_0$ of the other $a$ forms. Indeed the two ideal norms have residue characteristics exceeding $z$. Outside a fixed finite set the excluded density at $\ell$ is
\[
 \frac{1+\chi_{-\alpha}(\ell)+k-a+a\,{\bf1}_{\ell\le w_0}}{\ell}
           +O_k(\ell^{-2}),
\]
by counting lines. For squarefree $d\le X^{2/1000}$ of sieve primes each residue pair occurs in the disk with main term its area divided by $Pd^2$ and error $O_{\rm data}(\sqrt{X/P}/d+1)$, by the basis bound and coprimality with $P$. We may drop the prescribed progression in this upper bound. Apply the elementary Selberg weights described below with level $R_0=X^{1/1000}$ and choose $\varepsilon=1/(1000L_0)$, so $z=R_0^{1/L_0}$ for a sufficiently large fixed $L_0$. The density product is
\[
 \ll_{\rm data}(\log w_0)^{-a}(\log X)^{-1-k+a}
\]
by Mertens' theorem and convergence of the quadratic character sum over primes with weight $1/\ell$. The summed boundary error is $O_{\rm data}(R_0^6\sqrt{X/P}+R_0^8)$ by the bound $|\lambda_d|\le d$ below, which is negligible compared with the main bound. Restoring weights gives $O_{\rm data}(X/(P\log X))$. The sum of $1/P$ over the displayed range is $O_{\rm data}(\epsilon)+o(1)$ by the prime ideal theorem and partial summation, uniformly for fixed $\epsilon\in(0,1/100)$ in the coefficient of $\epsilon$. The lattice and upper-bound sieve constants just obtained can be taken independent of $\epsilon$ in that interval, since $X/P\ge X^{0.48}$. Thus the unnormalized semiprime contribution is $O_{\rm data}(\epsilon X/\log X)+o_{\rm data}(X/\log X)$ for each fixed $\epsilon$. A factor of residue degree two has only $O(X^{1/4+\epsilon})$ choices and the other ideal at most $O(X^{1/2+2\epsilon})$ choices, giving a negligible contribution even with the logarithmic weights. In the single prime sum the degree-two contribution is $O_{\rm data}(\sqrt X(\log X)^k)$.

Restoring the normalization in the sieve conclusion, choosing $A>k+2$, and letting $X\to\infty$ first and then $\epsilon\downarrow0$, we conclude that each smoothly weighted balanced term is $o(X/\log X)$. This suffices for the fixed-box asymptotic. Taking first a nonnegative smooth radial majorant for the annulus gives an $O(X/\log X)$ bound for the original nonnegative weights there; hence the argument for fixed angular modes passes to a smooth function by finite uniform trigonometric approximation. Approximate the indicator of the box from above and below by smooth nonnegative functions with integrals approaching $V$. Removing proper prime powers and dividing by the logarithms as above now gives \eqref{count}. No uniformity in shrinking boxes or in varying coefficients is asserted.

\subsection{Lifting two norms}
Fix $i\ne j$. Let $B$ have rows $l_i,l_j$ and $b_0=|\det B|$. Use four integer coordinates and set
\[
 (x,y)^{\rm t}=B^{-1}(a^2+b^2,c_1^2+d_1^2)^{\rm t}.
\]
Require integrality and the prescribed class. Each prime pair lifts with $a,c_1$ odd. For upper bounds allow all lifts and use the first coordinate in each pair for the order tests. By polar coordinates twice the real region $\mathcal R_N$ given by $(x,y)\in N\mathcal B$ has volume $\pi^2 b_0 V N^2$. Including all unit tests, the local measure is
\begin{equation}\label{measure}
 \mu_\ell=|b_0|_\ell\kappa_\ell^2\sigma_\ell,\quad
 \kappa_2=2,\qquad \kappa_\ell=1-\chi_{-4}(\ell)/\ell\quad(\ell>2).
\end{equation}
For odd $\ell$, $h\ge1$ and a unit $t$, $a^2+b^2=t\bmod\ell^h$ has $\ell^h\kappa_\ell$ solutions by counting the norm fibers over a finite field ($\ell-1$ in the split case, $\ell+1$ in the inert case) and smooth lifting. At $2$ for $t\equiv1\bmod8$ and $h\ge3$, one coordinate is odd and the other divisible by four. Each choice of the odd coordinate gives $2^{h-2}\cdot4$ pairs by the square root count. Apply this twice and change measure by $B$. Given the norm values the representations are independent and uniform on the two fibers, also when $\ell\mid b_0$, by summing over allowed pairs of norms at sufficiently high precision.

Consider the following events with probabilities relative to \eqref{measure}. For an event involving only $i$, use any second index $j\ne i$ for the lifting.
\begin{enumerate}
\item For $\ell>1000$, divisibility by $\ell$ of one order at each of $i,j$ has probability $O(\ell^{-2})$. Indeed for fixed norm $t$ each sign in $t+1\pm2a=0\bmod\ell$ fixes $a$, leaving at most two choices of $b$ modulo $\ell$.
\item For $\ell>1000$, divisibility of both orders at $i$ requires $a=0$ and $t=-1\bmod\ell$. This is excluded at primes of $m_0$. Otherwise the latter condition has probability at most $1/(\ell\sigma_\ell)$, and the former costs $O(1/\ell)$ conditionally.
\item For every prime $\ell$ the probability that $\ell^h$ divides either order at $i$ is $O(\ell^{-h/2})$ for $h\ge3$, with an absolute implied constant. Indeed for a fixed norm and sign the linear congruence for the first coordinate has at most one solution modulo $\ell^h$ at an odd prime, and at most two at $2$. Given this coordinate, a square congruence has at most $4\ell^{\lfloor h/2\rfloor}$ roots (separate the valuation of its right-hand side). Divide by the fiber size above and sum over the two signs.
\end{enumerate}

\subsection{An upper bound with an absolute constant}
For one event of local probability $\theta$ the number of prime pairs admitting such a lift is at most
\begin{equation}\label{upper}
 C_1\theta B_N+O_{\rm data}(N^{1.6})
\end{equation}
for the first two events at $\ell\le N^{1/100}$ and for any fixed power in the third case. The error may depend on fixed powers. The threshold for $N$ may depend on all fixed data but $C_1$ is absolute.

The constant is independent even of the determinant $b_0$. The local conditions at primes dividing it need not be transverse. In particular a bound with an unspecified dependence on the coefficients would not suffice here.

Here are details. Include the primes of $m_0$ and the event prime in a set $I$. At them impose all local tests, of combined measure $\theta\prod_{p\in I}\mu_p$. This uses a modulus $O_{\rm data}(\ell)$ for the first two events, and a fixed modulus for the third. For $p\notin I$ exclude failure of any unit test, of density $g(p)=1-\mu_p$. Then $0<g(p)\le32/p$ by \eqref{measure} and the bound on the number of excluded lines (all these primes exceed $1000$). Extend $g$ multiplicatively to squarefree integers. Put $R_0=N^{1/100}$ and $z_0=R_0^{1/L}$ with an absolute large $L$. Sieve at $p\le z_0$ outside $I$. The desired prime values exceed $z_0$ for large $N$, since the linear forms are strictly positive on the compact box and the quadratic form is positive there.

For a squarefree product $d\le R_0^2$ of sieving primes, requiring failure at each prime of $d$ gives count
\[
 \Vol(\mathcal R_N)\theta\prod_{p\in I}\mu_p\,g(d)
       +O_{\rm data}(N^{3/2}d N^{1/100}).
\]
Indeed $\mathcal R_N=\sqrt N\,\mathcal R_1$ has piecewise smooth boundary since the two norms are bounded away from zero on $\mathcal R_1$. For modulus $q'\ll_{\rm data} d N^{1/100}$, tiling by cubes gives boundary error $O_{\rm data}((\sqrt N/q')^3)$ per residue class. Sum over at most $(q')^4$ classes and apply the Chinese remainder theorem.

For completeness take Selberg weights $\lambda_d$ supported on these products $d\le R_0$ with $\lambda_1=1$. The square of their sum over divisors of the product of failed primes majorizes survival. Write $h(p)=g(p)/(1-g(p))$, extended multiplicatively, and $G_0=\sum_{r\le R_0}h(r)$ over the support. The main quadratic form is
\[
 \sum_{d,e}\lambda_d\lambda_e g(\lcm(d,e))
 =\sum_r\frac1{h(r)}
       \bigg(\sum_{r\mid d}\lambda_d g(d)\bigg)^2 .
\]
Set the inner sum to $\mu(r)h(r)/G_0$ with $\mu$ the M\"obius function. Indeed inversion gives $\lambda_d g(d)=\mu(d)h(d)G_0^{-1}\sum_{s\le R_0/d,\ (s,d)=1}h(s)$ on the sieve support. Thus $\lambda_1=1$, $|\lambda_d|\le h(d)/g(d)\le d$ and value $1/G_0$. Under the weights $h(r)$ on all squarefree products, normalized to mass one, the expectation of $\log r$ is $\sum_{p\le z_0,\ p\notin I}g(p)\log p\ll\log z_0$. Choosing $L$ large retains at least half the mass. Thus $1/G_0\le2\prod_{p\le z_0,\ p\notin I}\mu_p$. The total boundary error is $O_{\rm data}(N^{1.51}R_0^6)$.

For large $N$ all prime divisors of $m_0$ are below $z_0$. An extra event prime above $z_0$ contributes a factor at most one. In \eqref{measure}, $\prod_p |b_0|_p=1/b_0$ cancels the volume determinant, and $\prod_p\kappa_p^2$ converges in prime order to an absolute positive constant by the nonvanishing at $1$ of the Dirichlet $L$-function of $\chi_{-4}$. By Mertens' product theorem and convergence of $\mathfrak S$ the remaining product is $\ll\mathfrak S/(\log N)^{k+1}$ with an absolute constant for sufficiently large $N$. This proves \eqref{upper}. In particular no factor involving the contents or determinants of the forms remains in $C_1$.

\begin{proof}[Proof of Proposition~\ref{prime}]
For $\ell>N^{1/100}$ count directly. In the cross case fix $(a,b)$ in $O_{\rm data}(N)$ ways. On the region in question the norms grow linearly in $N$, so both order expressions are positive for large $N$. A nonzero order of size $O_{\rm data}(N)$ has $O_{\rm data}(1)$ such prime divisors. For each, fixing $c_1$ leaves at most two classes of $d_1\bmod\ell$, giving $O_{\rm data}(N/\ell+\sqrt N)$ second pairs. For the same index, fix $b$ first. The prime divides $b^2+1$ and $a$, giving $O_{\rm data}(\sqrt N/\ell+1)$ choices of $a$ per prime and $O_{\rm data}(N)$ second pairs. Together these counts are $o(B_N)$.

By \eqref{upper} the cost above a fixed $Y>1000$ up to $N^{1/100}$ is $\ll B_N\sum_{\ell>Y}\ell^{-2}+o(B_N)$. Choose an absolute $Y$ making the main cost less than $B_N/10$. Then choose an absolute $h\ge3$ so that the third event for all $\ell\le Y$ and all indices costs less than $B_N/10+o(B_N)$. By \eqref{count} pairs remain. Take $C_0=\prod_{\ell\le Y}\ell^h$ over primes. The exclusions cover both signs at different indices and opposite signs at the same index. This proves \eqref{order}.
\end{proof}

\begin{remark}
The order of quantifiers is important. The sieve dimension and the bounds on the conditional probabilities are absolute. We first fix $Y,h$ using these constants. For each system of forms we then let $N$ tend to infinity. In particular the sum of the errors in \eqref{upper} over the moving primes is $O_{\rm data}(N^{1.61})=o(B_N)$. The same $C_0$ works if extra primes are subsequently included in the fixed modulus, subject to the stated class conditions.
\end{remark}
\section{Joint solubility of the two square tests}\label{appb}
\begin{proof}[Proof of sufficiency in Proposition~\ref{terminal}]
For the converse, $j,k$ are positive odd squarefree integers, and $k\equiv1\bmod8$ since $1-b\in1+8\Z_2$ (here $\Z_2$ is the ring of $2$-adic integers). At $p\mid j$, evenness of the pole orders gives $v_p(b)>0$, and $1-b$ is a square unit at $p$. At $p\mid k$, a negative order of $b$ would give an even order of $1-b$, while a positive order would give order zero. Thus $b\equiv1\bmod p$ and is a square unit. So $j,k$ are squares modulo all prime divisors of each other. Put $J_0=\Supp(j)$, $K_0=\Supp(k)$, $R_0=\{r,q_*\}$, where $\Supp$ denotes prime support. We construct an odd squarefree $n$ containing $j r q_*$ and coprime to $k$. For $D=n,nk$ on
\[
 E_D:\ y^2=x^3-D^2x
\]
we seek non-torsion rational points with Kummer pairs $(x,x-D)$ of square classes $(j,B_D)$ satisfying $B_n B_{nk}\in r q_*\Q^{\times2}$.

\smallskip\noindent\textit{Descent equations.}
For an odd prime $p$ and an integer $v$ prime to $p$, write
\[
 [v/p]=\frac{1-(\frac vp)}2\in\F_2=\Z/2\Z,
\]
where $(\frac vp)\in\{1,-1\}$ is the ordinary Legendre symbol and the quotient on the right is taken in $\Z$ before reduction modulo $2$. Thus $[v/p]$ is the additive Legendre symbol: it equals zero for a nonzero square residue and one for a nonsquare residue. Index by $p\mid D$. Define the off-diagonal entries $A_{pv}=[v/p]$ for distinct primes and choose the diagonal so that $A\mathbf1=0$, where $\mathbf1$ is the column vector of all ones. Put $y_p=[-1/p]$, $z_p=[2/p]$, and let $y=(y_p)_{p\mid D}$ and $z=(z_p)_{p\mid D}$. Denote the corresponding diagonal matrices by $Y=\operatorname{diag}(y)$ and $Z=\operatorname{diag}(z)$. For squarefree $D\equiv5\pmod8$, \cite[Lemma 2.4]{BB} gives an injection of $E_D(\Q)/(2E_D(\Q)+E_D[2])$ into the solution space of
\begin{equation}\label{monsky}
 A a=Y b'\ \ \t{and}\ \  A b'=Y b'+Z a .
\end{equation}
The normalization in the proof of \cite[Lemma 2.4]{BB} is to make the first square class positive and the second of even order at $2$, by translating by rational two-torsion. A normalized point representing a nonzero class can be taken with $x>D$. Away from $2D$, a prime of positive valuation can divide at most one of $x,x-D,x+D$, and a negative valuation is shared by all three. The equation therefore gives even valuations away from $2D$. At $2$, if $v_2(x)>0$ both $x-D$ and $x+D$ are units, whereas if $v_2(x)<0$ all three orders agree. Thus $v_2(x)$ is even. For a column vector $c=(c_p)_{p\mid D}\in\F_2^{\{p:p\mid D\}}$, put $d(c)=\prod_{p:\,c_p=1}p$. The two vectors $a,b'$ encode the positive odd divisors $d(a),d(b')$ of $D$. Indeed, the Kummer pairs of $(0,0)$ and $(D,0)$ are $(-1,-D)$ and $(D,2)$ in the square-class group. Translation by the first changes the sign of the first class, while translation by the second changes the parity of the $2$-adic order of the second class. With the two normalizations, both coordinates are positive and supported at the odd prime divisors of $D$; they are precisely $d(a)$ and $d(b')$. All matrix operations in this proof are over $\F_2$.

\smallskip\noindent\textit{Six sets of original prime vertices.}
Take four new primes $P_0,P_3,P_4,P_5$ congruent to $3,7,5,3$ modulo $8$, respectively. For $\varepsilon\in\{0,1\}$, define six pairwise disjoint sets of primes by
\[
 S_0^{(\varepsilon)}=J_0,\ 
 S_1^{(\varepsilon)}=\{P_0\}\cup K^{(\varepsilon)},\
 S_2^{(\varepsilon)}=R_0,\
 S_3^{(\varepsilon)}=\{P_3\},\
 S_4^{(\varepsilon)}=\{P_4\},\
 S_5^{(\varepsilon)}=\{P_5\},
\]
where $K^{(0)}=\emptyset$ and $K^{(1)}=K_0$.
Think of the primes in these sets as original vertices. For $i=0,1,2$ distinguish a centre $c_i$ in $S_i^{(1)}$, taking $(c_0,c_1,c_2)=(p_*,P_0,q_*)$. For every $p\in S_i^{(1)}\setminus\{c_i\}$ introduce a distinct auxiliary prime $\ell_p\equiv1\pmod8$. At $\ell_p$ prescribe the Legendre bit one with $p$ and $c_i$, and zero with every other prime in the construction (including the other auxiliary primes). Since $\ell_p\equiv1\pmod8$, reciprocity gives the same bits in the reverse direction. Let $\mathcal L$ be the set of all auxiliary primes, and put
\[
 n=\prod_{\ell\in\mathcal L}\ell\times \prod_{i=0}^5\prod_{p\in S_i^{(0)}}p.
\]
Thus, for $D=n k^\varepsilon$, its prime support is the union of the six sets $S_i^{(\varepsilon)}$ and $\mathcal L$. All auxiliary primes occur in both systems, even those associated with $p\in K_0$ when $\varepsilon=0$. The product of the original primes in each of the six sets has residue $7,3,1,7,5,3$ modulo $8$, respectively. Consequently, $n\equiv nk\equiv5\pmod8$.

We specify the remaining symbols. Between old primes of $J_0,K_0,R_0$ retain the actual symbols. For a finite set $S$ of primes not containing $p$, write $[S/p]=[\prod_{q\in S}q\,/\,p]$ (the empty product is one). For an odd squarefree positive integer $m$ coprime to $v$, write $[v/m]=\sum_{p\mid m}[v/p]$ for the additive Jacobi symbol. For each new pair of primes prescribe one Legendre bit and use quadratic reciprocity to determine the reverse bit. Symbols between the already fixed primes are not changed.
\begin{enumerate}
\item For $p\in J_0\setminus\{p_*\}$, put $[P_0/p]=1$, and $[P_i/p]=0$ for $i=3,4,5$. Choose the four remaining bits at the centre $p_*$ so that $[P_0/j]=1$ and the values of $[j/P_i]$ for $i=3,4,5$ are $1,0,1$, respectively.
\item Put $[P_0/r]=[P_0/q_*]=1$. At $r$ set the three bits for $P_3,P_4,P_5$ to zero, and at $q_*$ set them to $1,1,0$.
\item For $v\mid k$ prescribe $[P_3/v]+[P_4/v]+[P_5/v]=[r q_*/v]$. Give these three columns sums $1,1,0$ over $v\mid k$. This is possible since $K_0\ne\varnothing$ and $[r q_*/k]=0$. For example put ones in the first two columns at a single vertex, zero elsewhere, and use $[r q_*/v]$ in the third column. The bits for $P_0$ at these vertices are immaterial.
\item Take $[P_0/P_i]=0,1,1$ for $i=3,4,5$, and $[P_3/P_4]=[P_3/P_5]=[P_4/P_5]=0$.
\end{enumerate}
Choose the four new primes successively and then the inserted primes, by the Chinese remainder theorem and Dirichlet's theorem on primes in arithmetic progressions. At each stage their specified residue modulo $8$ and their symbols at every previously chosen prime can be realized in a reduced residue class. All primes are chosen distinct from each other and from the primes of $jkrq_*$.

\smallskip\noindent\textit{Reduction and lifting.}
At $\ell_p$ associated with $p\in S_i^{(1)}\setminus\{c_i\}$, if $p\mid D$, the two equations in \eqref{monsky} reduce to
\[
 a_p+a_{c_i}=0\ \ \t{and}\ \ b'_p+b'_{c_i}=0.
\]
If $p\nmid D$, they give $a_{\ell_p}=a_{c_i}$ and $b'_{\ell_p}=b'_{c_i}$. Thus the original labels are constant on each $S_i^{(\varepsilon)}$. For each present noncentral vertex $p$, its own two equations determine $a_{\ell_p},b'_{\ell_p}$ uniquely, since the coefficients of these two unknowns in the respective equations are one.

Sum the original-vertex rows of each of the two equations in \eqref{monsky} over $S_i^{(\varepsilon)}$. For an auxiliary prime with both endpoints present the two contributions cancel, while one whose associated noncentral vertex is absent contributes zero because its labels agree with the centre labels. Terms from pairs within $S_i^{(\varepsilon)}$ vanish since the labels agree. Conversely, the auxiliary and noncentral rows together with the summed rows imply the centre rows; thus restriction to the common original labels gives a bijection between the full and reduced solution spaces.

Denote the two reduced column vectors by $\bar a,\bar b'\in\F_2^6$, with coordinates indexed by $i=0,\ldots,5$. Define the entries of the reduced coefficient matrix
$A_\varepsilon$ over $\F_2$ by
\[
 (A_\varepsilon)_{ij}
 =\sum_{p\in S_i^{(\varepsilon)}}
  \sum_{q\in S_j^{(\varepsilon)}}[q/p]
 \qquad (i\ne j)
\]
and
\[
 (A_\varepsilon)_{ii}
 =\sum_{\substack{0\le j\le5\\j\ne i}}
 (A_\varepsilon)_{ij}
 \qquad (i=0,\ldots,5).
\]
Thus every row of $A_\varepsilon$ has sum zero.
The diagonal matrices $\bar Y$ and $\bar Z$ have diagonal entries $\bar y_i=\sum_{p\in S_i^{(\varepsilon)}}y_p$ and $\bar z_i=\sum_{p\in S_i^{(\varepsilon)}}z_p$. In the order $0,\ldots,5$ these diagonals are $(1,1,0,1,0,1)$ and $(0,1,0,0,1,1)$, respectively, independent of $\varepsilon$. The two matrices $A_\varepsilon$ are
\[
 A_0=\begin{pmatrix}
 1&1&0&0&0&0\\0&0&0&1&1&0\\0&0&0&1&1&0\\
 1&0&1&1&0&1\\0&1&1&0&0&0\\1&1&0&0&0&0
 \end{pmatrix}\ \ \t{and}\ \ 
 A_1=\begin{pmatrix}
 1&1&0&0&0&0\\0&0&0&0&0&0\\0&0&0&1&1&0\\
 1&1&1&0&0&1\\0&0&1&0&1&0\\1&1&0&0&0&0
 \end{pmatrix}.
\]
Indeed the cross sums between the first three sets vanish except for $(A_\varepsilon)_{01}=1$. This follows from the mutual square conditions and the choices of symbols at $P_0$, including reciprocity at $p_*$. Adding $K_0$ changes the $(1,3),(3,1),(1,4),(4,1)$ entries by one, with the diagonals adjusted to keep zero row sums. In particular the reduced system is
\[
 \mathcal T_\varepsilon\binom{\bar a}{\bar b'}=0\ \ \t{with}\ \ 
 \mathcal T_\varepsilon=
 \begin{pmatrix}A_\varepsilon&\bar Y\\\bar Z&A_\varepsilon+\bar Y\end{pmatrix}.
\]
Direct multiplication shows that
\[
 v_\varepsilon=(1,0,0,0,0,0,\ 1,0,\varepsilon,1,1,1)^{\rm t}
 \in\ker(\mathcal T_\varepsilon),
\]
where $\rm t$ denotes transpose. The $11\times11$ minor of $\mathcal T_\varepsilon$ obtained by deleting the second row and the first column has determinant $1$ over $\F_2$ in both cases, by Gaussian elimination. Since $v_\varepsilon\ne0$, it follows that
\[
 \ker(\mathcal T_\varepsilon)=\F_2 v_\varepsilon.
\]
In terms of the two reduced vectors, this generator is
\[
 v_\varepsilon=\binom{\bar a}{\bar b'}\ \ \t{with}\ 
 \bar a=(1,0,0,0,0,0)^{\rm t}\ \t{and}\ 
 \bar b'=(1,0,\varepsilon,1,1,1)^{\rm t}.
\]

The unique lift of this vector to the full system has zero labels at all auxiliary primes. To see this, assign both labels zero at each auxiliary prime and check the noncentral rows as follows. At a $J_0$ leaf $p$ we have $y_p=z_p=0$. The edge to $P_0$ cancels the edge to the inserted vertex, and the sums to $K_0,R_0$ vanish separately. At the vertex $r$ the contributions from $P_0$ and its auxiliary prime cancel, with $[j/r]=[k/r]=0$. For an original vertex $v\in K_0$ in the system $D=nk$, the first equation holds by $[j/v]=0$, and the second holds by the prescribed sum of the three bits at $P_3,P_4,P_5$. In the system $D=n$, each auxiliary prime associated with $K_0$ has the labels of $P_0$, both zero as required. The reduction argument then gives the centre equations. Thus, for the lifted vectors $a,b'$ we have
\[
 d(a)=j\ \ \t{and}\ \ B_D=d(b')=jP_3P_4P_5(r q_*)^\varepsilon.
\]

\smallskip\noindent\textit{Positive rank in both cases.}
For squarefree $d>1$, let $\gamma(d)\in\F_2$ be the parity of the order of the subgroup of squares in the ideal class group of $\Q(\sqrt{-d})$. For $D\equiv5\pmod8$ the genus-point criterion of Tian, Yuan and Zhang \cite{TYZ}, in the form \cite[(2.4)]{BB}, gives positive rank if the equality
\[
 \sum_{d_0\cdots d_h=D}\ \prod_{i=0}^h\gamma(d_i)=1
\]
holds in $\F_2$,
where $h\ge1$, all $d_i$ are integers greater than one with $d_0\eq7\pmod 8$ and $d_1\eq3\pmod 8$, and 
$d_2,\ldots,d_h$ are congruent to $1$ modulo $8$ and unordered. We give the finite computation in detail. For a factor $d$ form the symbol matrix on its own primes, resetting its diagonal to give zero row sums. By the R\'edei formulas \cite[(2.5)]{BB}, for $d\equiv3,7\bmod8$ take the determinant deleting any one row and the matching column. For $d\equiv1\bmod8$ delete one column and append the column $z$. These determinants give $\gamma(d)$, with empty determinant one.

Use the involution of \cite[proof of Theorem 2.3]{BB}. An inserted prime in a contributing factor must have a neighbour there: otherwise its row, including the $z$-entry if present, vanishes. If this prime is the whole factor, the determinant in residue class $1$ is the single entry $z_p=0$. If it has only one neighbour there, delete the column of that neighbour in the determinant and expand along the inserted row. This removes the inserted prime without changing the value, since only the deleted column contains a changed diagonal. If two present endpoints of a subdivided edge are in different factors, move the inserted prime of the first such edge in a fixed ordering to the other endpoint's factor. This pairs equal contributions. In unpaired terms every set $S_i^{(\varepsilon)}$ lies in a single factor, together with all auxiliary primes associated with its centre when $i\le2$, including those whose noncentral vertices are absent.

A factor in an unpaired term is indexed by a nonempty subset $S\subseteq\{0,\ldots,5\}$: it consists of the original vertices in the corresponding sets, together with the associated auxiliary primes. Its determinant test reduces to the same rule on the submatrix of $A_\varepsilon$ indexed by $S$, again resetting its diagonal. Indeed, set the variable at one original centre (or a singleton vertex) to zero, corresponding to its deleted column. For residue $3$ or $7$ the missing row follows by summation, since the full symbol matrix has zero column sums by quadratic reciprocity: the sum of the off-diagonal row--column differences at a prime $p$ is $y_p(\sum_q y_q-y_p)=0$, since $\sum_q y_q=1$ in $\F_2$. For residue $1$ retain the extra unknown multiplying the column of $z_p$'s. The auxiliary rows identify endpoint variables, the noncentral rows determine the auxiliary variables, and the sums over the sets of original vertices give exactly the reduced equations, including the coefficients $\bar z_i$ of the extra unknown. This identifies the kernels of the two determinant tests. The product of the primes in the factor has residue $\prod_{i\in S}r_i\pmod8$, where $(r_0,\ldots,r_5)=(7,3,1,7,5,3)$.

For reproducibility, for each nonempty subset $S\subseteq\{0,\ldots,5\}$ form $A_S$ from $A_\varepsilon$ by retaining its off-diagonal entries in $S$ and setting $(A_S)_{ii}=\sum_{j\in S\setminus\{i\}}(A_\varepsilon)_{ij}$. Compute the product of the indicated residues modulo $8$. Discard residue $5$. In residue classes $3,7$ delete the row and column indexed by $\min S$; in residue class $1$ delete that column and append $\bar z|_S$, where $\bar z=(\bar z_i)_{i=0}^5$. Retain $S$ exactly when the resulting determinant is $1$ over $\F_2$. The subsets with determinant one are listed below; a string of digits denotes the set of the indicated indices.
\begin{center}
\begin{tabular}{cll}\toprule
$\bmod\,8$ & $\varepsilon=0$ & $\varepsilon=1$\\\midrule
$1$ & $15,0135,1234,2345,01235$ & $15,1234,2345$\\
$3$ & $1,5,013,234,0123,1345$ & $1,5,234$\\
$7$ & $0,3,14,23,124,135,0134,1235$ & $0,3,23$\\\bottomrule
\end{tabular}
\end{center}
For either column the only contributing partitions, listed in residue order $7,3,1$, are
\[
 (0,5,1234),\qquad (0,234,15),\qquad (0,1,2345).
\]
Thus the sum is odd for both curves. Positive rank supplies a nonzero class modulo doubles and two-torsion. By the injection into \eqref{monsky} and the one-dimensionality of its solution space, its normalized Kummer pair is exactly $(j,B_D)$ modulo squares. In particular a non-torsion representative realizes the two prescribed square classes at once.

For these points write $x=b u^2$ and set $s_D=y/(u(x-D))$. As in \cite{BB}, we have
\[
 s_D^2=b\frac{x+D}{x-D},\quad
 s_D^4-b^2\in bD\Q^{\times2},\qquad
 s_D^2+b=\frac{2bx}{x-D}\in 2B_D\Q^{\times2}.
\]
Taking $s=s_n$ and $t=s_{nk}$, the square class of the first right side of \eqref{bb} is $k(bn)(bnk)=1$ and that of the second right side is $(2B_n)(2B_{nk})=rq_*$, which is the square class of $\Lambda$. Both right sides are nonzero since the points have $x>D$ and $0<b<1$. This gives nonzero rational roots $z_*$ and $z_0$ as required.
\end{proof}

\medskip
\noindent{\bf AI disclosure.} We use AI in the preparation and final check of this manuscript.

\end{document}